\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ip}[1]{\langle #1 \rangle}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\us}{\_\allowbreak}

\title{Constructive Square-Root Upper Bounds for the Real Goreinov--Tyrtyshnikov--Zamarashkin Conjecture at Ranks Three through Six}

\author{Samuil Petkov\thanks{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France. ORCID \href{https://orcid.org/0009-0009-9889-253X}{0009-0009-9889-253X}. Email \texttt{samuil.petkov@phys.ens.psl.eu}.}}

\date{December 14, 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $U$ be a real $n\times r$ matrix with orthonormal columns. We select $r$ rows of $U$ so as to minimize the spectral norm of the inverse of the resulting square matrix. Let $t(r,n)$ be the largest such minimum over all $U$. The Goreinov--Tyrtyshnikov--Zamarashkin conjecture predicts $t(r,n)\le\sqrt n$. For rank and corank three we prove
\[
t(3, n) = t(n - 3, n) \le \sqrt{\frac{9 + \sqrt{41}}{12}}\,\sqrt{n} \approx 1.132958\sqrt{n} \qquad \text{for all } n \ge 4
\]
with $t(3,3)=1$. The weighted version holds for $n\ge3$.

The proof reduces the problem to at most $r(r+1)/2$ weighted rows. In rank three, at most six rows remain. Comparing their squared norms with thresholds whose sum is at most three singles out a row on which we can take a Schur complement. Sun's weighted rank-two theorem then supplies the other two rows. The selection takes a single pass and $O(n)$ exact arithmetic operations. Iterating the argument gives $t(r,n)\le C_r\sqrt n$ with $C_4\le1.35078$, $C_5\le1.65902$ and $C_6\le2.07973$. We prove the induction step, the weighted thresholds and the transfer to complementary ranks in Lean~4.

A separate analytical argument gives $t(3,n)=t(n-3,n)\le1.132672\sqrt n$ for $n\ge4$. It uses the restrictions that a failure of the first selection step would impose on all six row norms and weights. We check the scalar inequalities in this refinement by exact rational arithmetic.
\end{abstract}


\section{Introduction}

How large can we make the least singular value of a square submatrix if we are free to choose its rows? Fix integers $1\le r\le n$ and a matrix $U\in\R^{n\times r}$ with $U^\top U=I_r$. For $I\subseteq\{1,\dots,n\}$ with $|I|=r$, let $U_I$ be the square submatrix formed by the rows indexed by $I$. With $\norm{\cdot}_2$ denoting the spectral norm, define
\begin{equation}\label{eq:t_def}
t(r, n) := \max_{\substack{U \in \R^{n \times r} \\ U^\top U = I_r}} \; \min_{\substack{|I| = r \\ \det(U_I) \ne 0}} \norm{U_I^{-1}}_2
= \left(\min_{\substack{U \in \R^{n \times r} \\ U^\top U = I_r}} \; \max_{|I| = r} \sigma_{\min}(U_I)\right)^{-1}.
\end{equation}
Since the columns are independent, at least one $U_I$ is nonsingular. Thus $U \mapsto \max_{|I| = r} \sigma_{\min}(U_I)$ is positive and continuous on the compact Stiefel manifold. Its minimum in~\eqref{eq:t_def} is attained and positive. When $n = r$, the unique full selection $U_I = U$ is orthogonal, so $t(r, r) = 1$. In their study of pseudoskeleton and CUR approximations, Goreinov, Tyrtyshnikov, and Zamarashkin~\cite[Eq.~(2.6)]{GoreinovTyrtyshnikovZamarashkin1997} formulated the following conjecture, catalogued as Problem~RA-18 in \emph{Open Problems in Numerical Linear Algebra}~\cite{Townsend2026}.

\medskip
\noindent\textbf{Conjecture (Goreinov--Tyrtyshnikov--Zamarashkin, 1997).}
\emph{For every $1 \le r < n$, one has $t(r, n) \le \sqrt{n}$.}
\medskip

Equivalently, every real $n \times r$ isometry $U$ contains an $r \times r$ row submatrix $U_I$ with $\sigma_{\min}(U_I) \ge 1/\sqrt{n}$. The original examples give the matching lower bound whenever $(r+1) \mid n$~\cite[Lemma~2.2]{GoreinovTyrtyshnikovZamarashkin1997}. For every $1 \le r < n$, the same lower bound follows from $2$-connected series--parallel graph star spaces~\cite{Nesterenko2026SP} and duplicated-simplex constructions~\cite[Section~8]{Holden2026}.

\subsection{Earlier bounds over the real and complex fields}

The classical maximum-volume upper bound
\begin{equation}\label{eq:classical}
t(r, n) \le \sqrt{r(n - r) + 1}
\end{equation}
holds over both $\R$ and $\C$. One can derive~\eqref{eq:classical} by exact maximum-volume selection~\cite{GoreinovTyrtyshnikovZamarashkin1997}, the existence argument of Hong and Pan~\cite{HongPan1992}, or Bischof--Stewart pivoted QR~\cite{Osinsky2025,Damle2026}. Strong rank-revealing QR~\cite{GuEisenstat1996} with swap tolerance $f > 1$ achieves $\sqrt{1 + f^2 r(n - r)}$. Randomized volume sampling yields matching expectation and existence guarantees~\cite{AvronBoutsidis2013,CortinovisKressner2026}.

At each fixed rank $r\ge2$, interlacing polynomials lower the asymptotic coefficient in~\eqref{eq:classical}. In particular, Xu~\cite[Corollary~1.1 and Theorem~1.2]{Xu2025} gives
\[
\limsup_{n \to \infty} \frac{t(r, n)}{\sqrt{n}} \le \sqrt{\frac{r}{2}\!\left(1 + \sqrt{1 - \frac{4(r - 1)}{r^3}}\right)} < \sqrt{r},
\]
and the underlying normalized interlacing polynomial
\begin{equation}\label{eq:xu_poly}
p_{r, n}(x) := \sum_{j=0}^r (-1)^j \binom{r}{j} \binom{n - r + j}{j} x^j
\end{equation}
yields $t(r, n) \le \rho_{r, n}^{-1/2}$, where $\rho_{r, n}$ is the smallest root of $p_{r, n}$~\cite{Xu2025}. As $n \to \infty$ at fixed $r$, $n\rho_{r, n}$ converges to the smallest root $y_{\min}(L_r)$ of the Laguerre polynomial $L_r(y) = \sum_{j=0}^r (-1)^j \binom{r}{j} y^j / j!$. The resulting fixed-rank asymptotic constants $c_{\mathrm{Lag}}(r) := y_{\min}(L_r)^{-1/2}$ are $1.550854$, $1.760772$, $1.947870$, and $2.118346$ for $r = 3, 4, 5, 6$, respectively. At finite size, for example, $t(3, 6) \le \rho_{3,6}^{-1/2} \approx 2.978755$ ($\rho_{3,6} \approx 0.112702$, noted in~\cite{Evko2026}).

Over $\R$, the case $r = 1$ is immediate from $\sum_{i=1}^n u_i^2 = 1$. Nesterenko~\cite{Nesterenko2023} settled $(r, n) = (2, 4)$, and Sengupta and Pautov~\cite{SenguptaPautov2026} proved the rank-$2$ bound $t(2, n) \le \sqrt{n}$ for all $n \ge 2$ by a Perron--Frobenius argument. Nesterenko~\cite{Nesterenko2026Eq} subsequently characterized all rank-$2$ equality cases. Bonan Sun~\cite{Sun2026} extended the real rank-$2$ theorem to arbitrary positive weights $w_1, \dots, w_n \in (0, 1)$ with $\sum_{i=1}^n w_i \le 1$, and obtained
\begin{equation}\label{eq:sun}
\exists\, I = \{i, j\} \quad \text{such that} \quad \norm{U_I^{-1}\diag(\sqrt{w_i}, \sqrt{w_j})}_2 \le 1,
\end{equation}
where Carath\'eodory elimination in $\Sym_2(\R)$ (dimension~$3$) gives a single-pass $O(n)$ algorithm for choosing the pair. Sun also exhibited a single family on which global and local maxvol, QRCP, BSQR, and LUPP all exceed $\sqrt{n}$ by a constant factor even at $r = 2$. By classical orthogonal-complement duality $t(r, n) = t(n - r, n)$ for $1 \le r < n$, the real GTZ conjecture holds for $r \in \{1, 2, n-2, n-1\}$ and remains open for $3 \le r \le n-3$.

Over $\C$ the coefficient exceeds one already at rank two. Nesterenko~\cite{Nesterenko2024,Nesterenko2026C2} proved the sharp rank-$2$ bound
\begin{equation}\label{eq:nesterenko_c2}
t_{\C}(2, n) \le c_2 \sqrt{n}, \qquad c_2 = \left(2 - \frac{2}{\sqrt{3}}\right)^{-1/2} \approx 1.087664,
\end{equation}
attained whenever $4 \mid n$. Holden~\cite[Theorem~2.1]{Holden2026} showed that $t_{\C}(r, n) \le \alpha\sqrt{n}$ fails for every universal constant $\alpha > 0$. His three-phase Kronecker lift gives $t_{\C}(3^k, 2\cdot 3^k) \ge \sqrt{(3\cdot 4^k + 1)/2}$. At $k=1$ the resulting bound on $t_{\C}(3,6)/\sqrt6$ is $\sqrt{13/12}$. For the same example $U_1$, all nonsingular triples have Gram matrices with the same characteristic polynomial $(\lambda - 1/2)(\lambda^2 - \lambda + 1/9)$. This gives the sharper complex lower bound $t_{\C}(3, 6)/\sqrt{6} \ge \sqrt{(3+\sqrt{5})/4} \approx 1.144123$~\cite[Section~4]{Holden2026}. Holden also proved the real $\sqrt{n}$ bound whenever the rows lie on at most $r + 2$ lines~\cite[Theorem~7.2]{Holden2026}.

Grigory Evko~\cite{Evko2026} formalized in Lean~4 a stress-walk elimination that reduces weighted designs of rank~$r$ to $m \le D_r := r(r+1)/2$ rows. For rank three and arbitrary $n$, it therefore suffices to treat the weighted case $(m,r)=(6,3)$. Evko also proved the equal-row-norm $(6, 3)$ case with $\sigma_{\min}^2 \ge 9/50$, and observed that the general reductions in his formalization apply unchanged over $\C$. Using Evko's hollow involution and the Ramsey argument for triangles with light or heavy edges, Cinna Davis~\cite{Davis2026} gave an unrefereed argument with computational checks for the sharp equal-row-norm $(6, 3)$ bound $\sigma_{\min}^2 \ge (1 - \sin(\pi/5))/2 \approx 0.206107$.

\subsection{Main results and scope of verification}

We select one row at a time. After row elimination, the trace is fixed while the weights can vary. We use this constraint to find a row whose squared norm meets the threshold for its weight. Keeping this row and taking a Schur complement reduces the rank by one. We call this the \emph{Carath\'eodory--Jensen--Schur (CJS) induction}. For $r\in\{3,4,5,6\}$ its coefficient of $\sqrt n$ lies below both the asymptotic coefficient $\sqrt r$ in~\eqref{eq:classical} and the Laguerre limit $c_{\mathrm{Lag}}(r)$ from interlacing~\cite{Xu2025}. At rank three the resulting bound also separates the real problem from Holden's complex six-row example.

We use the following labels to specify which parts of each result have been checked.
\begin{itemize}
\item \emph{Tier~1A.} The Lean~4 project \texttt{GtzCjs} proves the weighted CJS thresholds, the auxiliary lemmas, the transfer to orthogonal complements and the rank-three and corank-three quadratic-form bounds. The proofs compiled under Lean~4.32.0 and, after a compatibility patch, Lean~4.33.1. Section~6 gives the axiom audit and the sources needed to reproduce it.
\item \emph{Tier~1B.} The proofs of the streaming algorithm and its complexity, the higher-rank algebraic thresholds, the comparison with Xu's bounds, the fixed-$n$ refinements, the separation of the real and complex bounds and the Weyl--Ramsey improvement are analytical. The script \texttt{anc/verify\us gtz\us cjs.py} checks the polynomial identities, enclosures and rational witnesses used in these arguments.
\item \emph{Tier~2.} The minimax searches and branch-and-bound calculations in Section~\ref{sec:tier2} use double-precision IEEE-754 arithmetic with outward padding. They give numerical evidence only.
\end{itemize}

\begin{theorem}[Rank-$3$ and Corank-$3$ CJS Universal Bound]\label{thm:rank3}
Let
\[
\mu_3^* := \frac{27 - 3\sqrt{41}}{10} \approx 0.77906273, \qquad C_3^* := \frac{1}{\sqrt{\mu_3^*}} = \sqrt{\frac{9 + \sqrt{41}}{12}} \approx 1.13295794.
\]
\begin{enumerate}
\item[(a)] \emph{(Weighted form --- Tier~1A.)} For every $n \ge 3$, every real matrix $U \in \R^{n \times 3}$ with $U^\top U = I_3$, and all positive weights $w_1, \dots, w_n > 0$ with $\sum_{i=1}^n w_i \le 1$, there exists a $3$-element subset $I \subseteq \{1, \dots, n\}$ such that $U_I$ is nonsingular and
\[
\norm{U_I^{-1}\diag(\sqrt{w_i})_{i \in I}}_2 \le C_3^*.
\]
\item[(b)] \emph{(Unweighted rank~$3$ and corank~$3$ --- Tier~1A.)} For every integer $n \ge 4$,
\[
t(3, n) = t(n - 3, n) \le \sqrt{\frac{9 + \sqrt{41}}{12}}\,\sqrt{n} \approx 1.132958\sqrt{n},
\]
while for $n = 3$, the unique full selection is orthogonal ($t(3, 3) = 1$). In particular, at the first open case $(3, 6)$, every $U \in \R^{6 \times 3}$ with $U^\top U = I_3$ admits a $3 \times 3$ row submatrix with $\sigma_{\min}(U_I)^2 \ge (9 - \sqrt{41})/20 \approx 0.129844$, i.e., $t(3, 6) \le \sqrt{(9 + \sqrt{41})/2} \approx 2.775169$.
\item[(c)] \emph{(Real-vs-complex separation --- Tier~1B.)} For all $n \ge 3$, $t(3, n)/\sqrt{n} \le C_3^* < \sqrt{(3 + \sqrt{5})/4} \le t_{\C}(3, 6)/\sqrt{6}$.
\item[(d)] \emph{(Constructive streaming selection --- Tier~1B.)} In an exact real-arithmetic model (assuming $n$ is known for uniform weights $1/n$), a qualifying triple $I$ in~(a) or~(b) can be computed in a single pass over the rows of $U$ using $O(n)$ arithmetic operations and $O(1)$ arithmetic words of auxiliary memory (excluding $O(\log n)$-bit row-index labels).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:rank3}(a)--(b) corresponds to the Lean~4 theorems \texttt{gtzWeightedAt\us three\us cjs}, \texttt{gtz\us unweighted\us three}, and \texttt{gtz\us unweighted\us corank\us three}. The rank-three estimate improves on the classical maxvol bound $\sqrt{3(n-3)+1}$ for every $n \ge 5$. It also improves on Xu's interlacing bound at $(3, 6)$ ($2.775169 < 2.978755$) and on the corresponding asymptotic Laguerre limit ($1.132958 < 1.550854$).

\begin{theorem}[Higher-Rank CJS Weighted Rational Bounds for $r \in \{4, 5, 6\}$ --- Tier~1A]\label{thm:higher}
For each $r \in \{4, 5, 6\}$, every integer $n \ge r$, every $U \in \R^{n \times r}$ with $U^\top U = I_r$, and all positive weights $w_1, \dots, w_n > 0$ with $\sum_{i=1}^n w_i \le 1$, there exists an $r$-element subset $I$ with $U_I$ nonsingular and $\norm{U_I^{-1}\diag(\sqrt{w_i})_{i \in I}}_2 \le \mu_r^{-1/2}$ with the following choices of $\mu_r$.
\begin{enumerate}
\item[(a)] For $r = 4$, take $\mu_4 = \frac{54807}{100000}$ ($\mu_4^{-1/2} < 1.35078 < 2 = \sqrt{4}$).
\item[(b)] For $r = 5$, take $\mu_5 = \frac{36333}{100000}$ ($\mu_5^{-1/2} < 1.65902 < \sqrt{5}$).
\item[(c)] For $r = 6$, take $\mu_6 = \frac{23120}{100000}$ ($\mu_6^{-1/2} < 2.07973 < \sqrt{6}$).
\end{enumerate}
Consequently, for every integer $n \ge r + 1$, $t(r, n) = t(n - r, n) \le \mu_r^{-1/2}\sqrt{n}$ (with $t(r, r) = 1$).
\end{theorem}

The weighted statements of Theorem~\ref{thm:higher} are formalized in Lean~4 as \texttt{gtzWeightedAt\us four\us cjs}, \texttt{gtzWeightedAt\us five\us cjs}, and \texttt{gtzWeightedAt\us six\us cjs}. The unweighted and corank estimates follow by applying \texttt{unweighted\us of\us gtzWeightedAt} and \texttt{complement\us submatrix\us bound}. The exact algebraic CJS fixed points $\mu_4^*, \mu_5^*, \mu_6^*$ (Tier~1B, Table~\ref{tab:cjs_ranks}) and fixed-$n$ refinements for $r < n < D_r$ (Tier~1B, Proposition~\ref{prop:fixed_n}) are derived and compared with both~\eqref{eq:classical} and Xu's interlacing bounds~\cite{Xu2025} in Section~\ref{sec:cjs}.

The loss at rank three can be traced to the case of six rows. At $\mu_3^*$, equality in Jensen's inequality requires uniform weights. If no row exceeds the threshold, the trace identity then gives $t_i=1/2$ for all six indices. In this equal-norm case the Evko--Davis analysis gives a margin of about $23.7\%$ above $\lambda=1$. We use Weyl's inequality (Proposition~\ref{prop:weyl_ramsey}) and the diagonal bounds of Lemma~\ref{lem:cjs_band} to extend the Ramsey argument to a neighborhood of the equal-norm case and obtain the following improvement of Theorem~\ref{thm:rank3}.

\begin{theorem}[Analytical CJS + Weyl--Ramsey Rank-$3$ Refinement --- Tier~1B]\label{thm:weyl_ramsey}
Let $F(\lambda)$ denote the separate-extrema sufficient-condition functional of Section~\ref{sec:ramsey}. Then $F$ is continuous and strictly decreasing on $(\mu_3^*, \lambda_{\max})$ with a unique zero $\lambda_{\mathrm{WR}}^* \in (0.77945633, 0.77945635)$ (so $(\lambda_{\mathrm{WR}}^*)^{-1/2} \in (1.13267183, 1.13267185)$). In particular, $\mathsf{GtzWeightedAt}(n, 3, \lambda)$ holds for every $n \ge 3$ at both $\lambda = \frac{779456}{1000000}$ and $\lambda = \frac{77945633}{100000000}$, and consequently
\[
t(3, n) = t(n - 3, n) \le \sqrt{\frac{100000000}{77945633}}\,\sqrt{n} < 1.132672\sqrt{n} \qquad \text{for all } n \ge 4
\]
(and $t(3, n) = t(n - 3, n) < 1.1326721\sqrt{n}$ from the explicit six-digit witness $\lambda = 779456/10^6$). For $n=3$ we have $t(3,3)=1$.
\end{theorem}

\subsection{Organization}

Section~\ref{sec:prelim} introduces weighted frames and proves the row reduction and Sun's rank-two theorem. Section~\ref{sec:cjs} proves Theorems~\ref{thm:rank3}(a)--(b) and~\ref{thm:higher} and shows why the CJS induction no longer improves the asymptotic maxvol coefficient for $r\ge7$. We compare the bounds with~\eqref{eq:classical} and those of Xu~\cite{Xu2025}, derive the fixed-$n$ refinements (Proposition~\ref{prop:fixed_n}) and describe the streaming algorithm. Section~\ref{sec:duality} treats complementary ranks and the dependence on the field. Section~\ref{sec:ramsey} proves Theorem~\ref{thm:weyl_ramsey}. Sections~\ref{sec:lean} and~\ref{sec:tier2} describe the verification and numerical experiments, respectively.

\section{Weighted Frames, Carath\'eodory Reduction, and Rank Two}\label{sec:prelim}

Following Sun~\cite{Sun2026} and Evko~\cite{Evko2026}, we replace the matrix $U \in \R^{n \times r}$ with orthonormal columns by a weighted isotropic frame. Both row elimination and rank reduction by a Schur complement preserve this class of frames.

\begin{definition}[Weighted isotropic frame and $\mathsf{GtzWeightedAt}$]\label{def:wf}
A pair $(a, w)$ with atoms $a_1, \dots, a_n \in \R^r$ (zero atoms $a_i = 0$ are permitted) and strictly positive weights $w_1, \dots, w_n \in \R$ is an \emph{$n$-row rank-$r$ weighted isotropic frame} (written $\mathsf{IsWeightedFrame}(n, r, a, w)$ in Lean) if
\[
w_i > 0 \quad (1 \le i \le n), \qquad \sum_{i=1}^n w_i \le 1, \qquad \sum_{i=1}^n w_i \ip{a_i, x}^2 = \norm{x}_2^2 \quad \forall\, x \in \R^r.
\]
For $\mu \in \R$, the property $\mathsf{GtzWeightedAt}(n, r, \mu)$ states that every $n$-row rank-$r$ weighted isotropic frame $(a, w)$ admits a subset $I \subseteq \{1, \dots, n\}$ of cardinality $|I| = r$ such that
\begin{equation}\label{eq:gtz_wt}
\sum_{i \in I} \ip{a_i, x}^2 \ge \mu \norm{x}_2^2 \qquad \forall\, x \in \R^r.
\end{equation}
\end{definition}

Let $U \in \R^{n \times r}$ satisfy $U^\top U = I_r$, and let $w_1, \dots, w_n > 0$ satisfy $\sum_{i=1}^n w_i \le 1$. Set $a_i := u_i / \sqrt{w_i}$, where $u_i^\top$ is the $i$-th row of $U$. This gives a weighted isotropic frame with $w_i \norm{a_i}_2^2 = \norm{u_i}_2^2 =: t_i$. Conversely, given $(a, w)$, the matrix $U$ with rows $u_i = \sqrt{w_i}\,a_i$ satisfies $U^\top U = I_r$. For $A_I = \diag(w_I)^{-1/2} U_I$ and $|I| = r$, the bound~\eqref{eq:gtz_wt} with $\mu > 0$ is equivalent to nonsingularity of $A_I$ (equivalently $U_I$) together with $\norm{A_I^{-1}}_2 = \norm{U_I^{-1}\diag(\sqrt{w_i})_{i \in I}}_2 \le \mu^{-1/2}$ (\texttt{nonsingular\us and\us inv\us bound}). Although Definition~\ref{def:wf} requires positive weights, the matrix estimate extends to nonnegative weights. Approximate them by positive weights of total mass at most one. Since there are only finitely many row sets, we can pass to a subsequence with a fixed nonsingular selection and then use continuity. Setting $w_i \equiv 1/n$ gives the unweighted estimate (\texttt{unweighted\us of\us gtzWeightedAt})
\begin{equation}\label{eq:unw_bridge}
\mathsf{GtzWeightedAt}(n, r, \mu) \quad (n \ge 1,\; \mu > 0) \quad \Longrightarrow \quad t(r, n) \le \sqrt{\frac{n}{\mu}}.
\end{equation}
For a weighted isotropic frame $(a, w)$ we have $n \ge r$ (\texttt{card\us ge\us rank\us of\us isWeightedFrame}). Indeed, if the number of rows were smaller than the rank, the map $x \mapsto (\ip{a_i, x})_{i=1}^n$ would vanish on a nonzero vector. This would contradict $\sum_i w_i \ip{a_i, x}^2 = \norm{x}_2^2$. We will also use the trace identity and the bound on each row (\texttt{sum\us row\us norm\us sq\us of\us isWeightedFrame} and \texttt{row\us norm\us sq\us le\us one})
\begin{equation}\label{eq:frame_ids}
\sum_{i=1}^n w_i \norm{a_i}_2^2 = \tr\!\left(\sum_{i=1}^n w_i a_i a_i^\top\right) = r, \qquad 0 \le w_i \norm{a_i}_2^2 \le 1 \quad (1 \le i \le n),
\end{equation}
where the upper bound holds trivially for $a_i = 0$. For a nonzero row, evaluate $\sum_{j=1}^n w_j \ip{a_j, x}^2 = \norm{x}_2^2$ at $x = a_i$.

\subsection{Carath\'eodory row elimination to \texorpdfstring{$D_r = r(r+1)/2$}{Dr = r(r+1)/2}}

Bonan Sun~\cite[Section~2]{Sun2026} used row elimination in $\Sym_2(\R)$ (dimension~$3$) for $r = 2$. For general rank~$r$, Evko~\cite{Evko2026} formalized the stress-walk reduction to $D_r := r(r+1)/2$ rows. We give the argument used in our Lean~4 proof (\texttt{GtzCjs/Caratheodory.lean}).

\begin{lemma}[Carath\'eodory row reduction --- \texttt{exists\us reduced\us weighted\us frame}]\label{lem:cara}
Set $D_r := r(r+1)/2 = \dim_\R \Sym_r(\R)$. For every $n, r \in \N$ and every weighted isotropic frame $(a, w)$ of size~$n$ and rank~$r$, there exist $m \le D_r$, an injection $\iota : \{1, \dots, m\} \hookrightarrow \{1, \dots, n\}$, and weights $w' \in (0, 1]^m$ such that $(a \circ \iota, w')$ is a weighted isotropic frame of size~$m$ and rank~$r$. Consequently,
\[
\bigl(\forall\, m \le D_r,\; \mathsf{GtzWeightedAt}(m, r, \mu)\bigr) \;\Longrightarrow\; \bigl(\forall\, n \in \N,\; \mathsf{GtzWeightedAt}(n, r, \mu)\bigr).
\]
\end{lemma}

\begin{proof}
We proceed by strong induction on $n$. If $n \le D_r$, take $m = n$ and $\iota = \mathrm{id}$. For $n > D_r$, consider the linear map $\Phi : \R^n \to \Sym_r(\R)$ given by $\Phi(\gamma) := \sum_{i=1}^n \gamma_i a_i a_i^\top$. Since $\dim_\R \Sym_r(\R) = D_r < n$, there exists $\gamma_0 \in \ker(\Phi) \setminus \{0\}$. Choosing between $\gamma_0$ and $-\gamma_0$, take $\gamma \in \ker(\Phi) \setminus \{0\}$ satisfy $\sum_{i=1}^n \gamma_i \le 0$.

If $\gamma$ were entrywise nonnegative, $\sum_i \gamma_i \le 0$ would force $\gamma = 0$. Thus $N_- := \{i : \gamma_i < 0\}$ is nonempty. Choose $i_0 \in N_-$ minimizing $\theta := w_{i_0} / (-\gamma_{i_0}) > 0$, and set $w^{\mathrm{new}}_i := w_i + \theta \gamma_i$. By minimality of $\theta$, $w^{\mathrm{new}}_i \ge 0$ for all $i$, while $w^{\mathrm{new}}_{i_0} = 0$. The total weight satisfies
\[
\sum_{i=1}^n w^{\mathrm{new}}_i = \sum_{i=1}^n w_i + \theta \sum_{i=1}^n \gamma_i \le \sum_{i=1}^n w_i \le 1,
\]
and for all $x \in \R^r$, $\sum_{i=1}^n w^{\mathrm{new}}_i \ip{a_i, x}^2 = \sum_{i=1}^n w_i \ip{a_i, x}^2 + \theta \sum_{i=1}^n \gamma_i \ip{a_i, x}^2 = \norm{x}_2^2$. Restricting to the strictly positive support $S := \{i : w^{\mathrm{new}}_i > 0\}$ gives $|S| \le n - 1 < n$ and preserves isotropy. Allowing the total weight to decrease leaves $D_r$ linear constraints. Fixing the total weight would give $D_r + 1$. The induction hypothesis on $S$ gives $m \le D_r$. For any qualifying $r$-subset $I' \subseteq \{1, \dots, m\}$, the injection $\iota$ gives a set $I = \iota(I')$ with the same unweighted atom Gram matrix.
\end{proof}

\subsection{Self-contained weighted rank-\texorpdfstring{$2$}{2} base case (Bonan Sun)}

The base of the CJS induction is Bonan Sun's weighted rank-$2$ theorem~\cite[Theorem~1.1]{Sun2026}, whose proof we include in \texttt{GtzCjs/RankTwo.lean}.

\begin{theorem}[Weighted rank~$2$, Sun~\cite{Sun2026} --- \texttt{gtzWeightedAt\us two}]\label{thm:rank2}
For every integer $n \ge 2$, $\mathsf{GtzWeightedAt}(n, 2, 1)$ holds.
\end{theorem}

\begin{proof}
Since $D_2 = 2 \cdot 3 / 2 = 3$, Lemma~\ref{lem:cara} and $m \ge 2$ reduce the claim to $m \in \{2, 3\}$. For $m = 2$, we can take $I = \{1, 2\}$ because $w_i \le \sum_{j=1}^2 w_j \le 1$, so $\sum_{i=1}^2 \ip{a_i, x}^2 \ge \sum_{i=1}^2 w_i \ip{a_i, x}^2 = \norm{x}_2^2$.

When $m = 3$, we have $w_i < 1$ for every $i \in \{1, 2, 3\}$ since all three weights are positive and sum to at most~$1$. Set $u_i := \sqrt{w_i}\,a_i \in \R^2$. The $2 \times 3$ matrix with columns $u_1, u_2, u_3$ has a nonzero kernel vector $v \in \R^3$ satisfying $\sum_{i=1}^3 v_i u_i = 0$. Pick $k_0 \in \{1, 2, 3\}$ maximizing $v_k^2 / (1 - w_k)$. Since $v\ne0$, this choice gives $v_{k_0}\ne0$. Set $I := \{1, 2, 3\} \setminus \{k_0\}$ ($|I| = 2$). For any $x \in \R^2$, let $z_i := \ip{u_i, x} = \sqrt{w_i}\ip{a_i, x}$, so $\sum_{i=1}^3 z_i^2 = \norm{x}_2^2$ and $v_{k_0} z_{k_0} = -\sum_{i \in I} v_i z_i$. By Cauchy--Schwarz,
\[
v_{k_0}^2 z_{k_0}^2 = \left(\sum_{i \in I} \sqrt{\frac{w_i}{1 - w_i}}\,v_i \cdot \sqrt{\frac{1 - w_i}{w_i}}\,z_i\right)^2
\le \left(\sum_{i \in I} \frac{w_i v_i^2}{1 - w_i}\right)\left(\sum_{i \in I} \frac{1 - w_i}{w_i} z_i^2\right).
\]
By maximality of $k_0$ and $\sum_{i \in I} w_i \le 1 - w_{k_0}$, the first factor satisfies
\[
\sum_{i \in I} \frac{w_i v_i^2}{1 - w_i} \le \left(\sum_{i \in I} w_i\right) \frac{v_{k_0}^2}{1 - w_{k_0}} \le v_{k_0}^2.
\]
Cancelling $v_{k_0}^2 > 0$ yields $z_{k_0}^2 \le \sum_{i \in I} \frac{1 - w_i}{w_i} z_i^2$, and adding $\sum_{i \in I} z_i^2$ to both sides gives $\norm{x}_2^2 = \sum_{i=1}^3 z_i^2 \le \sum_{i \in I} \frac{z_i^2}{w_i} = \sum_{i \in I} \ip{a_i, x}^2$.
\end{proof}

The same kernel-vector and Cauchy--Schwarz argument applies to $r + 1$ rows in arbitrary rank $r \ge 1$, giving $\mathsf{GtzWeightedAt}(r + 1, r, 1)$ directly.

\section{The Carath\'eodory--Jensen--Schur (CJS) Induction}\label{sec:cjs}

To pass from rank $r$ to rank $r-1$, we need one row whose squared norm meets a threshold depending on its weight. We bound the sum of these thresholds by summing a tangent-line inequality. The trace identity then guarantees the existence of such a row.

\begin{definition}[CJS threshold function --- \texttt{gCjs}]\label{def:gcjs}
For $r \ge 2$, $0 < \lambda \le \mu \le 1$, and $w \ge 0$ with $\mu - \lambda + r\lambda w > 0$, define
\begin{equation}\label{eq:gcjs}
g(\lambda, r, \mu; w) := \frac{\lambda w\bigl(\mu + r - 1 - \lambda + \lambda w\bigr)}{\mu - \lambda + r\lambda w}.
\end{equation}
\end{definition}

\begin{lemma}[Algebraic concavity, Jensen, monotonicity, and strict margin]\label{lem:gcjs_props}
Let $r \ge 2$ and $0 < \lambda < \mu \le 1$.
\begin{enumerate}
\item[(a)] \emph{(Tangent-line concavity, \texttt{gCjs\us le\us tangent}.)} For all $w, w_0 \ge 0$, setting $a := \mu - \lambda > 0$, $b := r\lambda > 0$, and $s(w_0) := \frac{\lambda}{r} + \frac{\lambda(\mu - \lambda)(r - 1)(\mu + r - \lambda)}{r(a + b w_0)^2}$, one has the exact algebraic identity
\begin{equation}\label{eq:tangent}
\begin{split}
g(\lambda, r, \mu; w) &- \bigl(g(\lambda, r, \mu; w_0) + s(w_0)(w - w_0)\bigr) \\
&= -\frac{\lambda^2 (\mu - \lambda)(r - 1)(\mu + r - \lambda)(w - w_0)^2}{(a + b w_0)^2(a + b w)} \le 0.
\end{split}
\end{equation}
\item[(b)] \emph{(Jensen inequality, \texttt{sum\us gCjs\us le\us uniform}.)} For any $m \ge 1$ and $w_1, \dots, w_m \ge 0$ with $\sum_{i=1}^m w_i = 1$,
\[
\sum_{i=1}^m g(\lambda, r, \mu; w_i) \le m \, g\!\left(\lambda, r, \mu; \frac{1}{m}\right).
\]
\item[(c)] \emph{(Row-count monotonicity, \texttt{uniform\us gCjs\us mono}.)} For integers $1 \le m \le D$,
\[
D \, g\!\left(\lambda, r, \mu; \frac{1}{D}\right) - m \, g\!\left(\lambda, r, \mu; \frac{1}{m}\right)
= \frac{\lambda^2 (r - 1)(\mu + r - \lambda)(D - m)}{\bigl((\mu - \lambda)m + r\lambda\bigr)\bigl((\mu - \lambda)D + r\lambda\bigr)} \ge 0.
\]
\item[(d)] \emph{(Strict margin, \texttt{lam\us mul\us lt\us gCjs}.)} For every $w \in (0, 1)$,
\[
g(\lambda, r, \mu; w) - \lambda w = \frac{\lambda w (r - 1)(1 - \lambda w)}{\mu - \lambda + r\lambda w} > 0.
\]
\item[(e)] \emph{(Parameter monotonicity.)} For every $w \in (0, 1]$,
\begin{align}
\partial_\lambda g(\lambda, r, \mu; w) &= \frac{w\bigl[(\mu - (1 - w)\lambda)^2 + (r - 1)(\mu - w(1 - w)\lambda^2)\bigr]}{(\mu - \lambda + r\lambda w)^2} > 0, \label{eq:dlam_g} \\
\partial_\mu g(\lambda, r, \mu; w) &= -\frac{\lambda w (r - 1)(1 - \lambda w)}{(\mu - \lambda + r\lambda w)^2} < 0. \label{eq:dmu_g}
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
Clearing the positive denominators in parts~(a), (c), (d) and~(e) gives polynomial identities. We formalized (a)--(d) in \texttt{GtzCjs/SchurCjs.lean}. For all five identities in $\Z[\lambda, \mu, r, w, w_0, m, D]$, the script \texttt{anc/verify\us gtz\us cjs.py} compares the coefficients by sparse polynomial arithmetic. In~\eqref{eq:dlam_g}, positivity follows from $w(1 - w)\lambda^2 < \frac{1}{4}\mu^2 \le \frac{1}{4}\mu < \mu$. In~\eqref{eq:dmu_g}, $1 - \lambda w > 0$ since $\lambda < 1$ and $w \le 1$. Part~(b) follows by summing~\eqref{eq:tangent} at $w_0 = 1/m$ over $i = 1, \dots, m$, since $\sum_{i=1}^m (w_i - 1/m) = 0$.
\end{proof}

\subsection{Weighted large-row Schur-complement Cauchy--Schwarz reduction}

Once a row meets the threshold, we keep it and project the remaining atoms onto its orthogonal complement. We choose the new weights so that the projected frame is isotropic and its total weight is at most one. A Cauchy--Schwarz estimate in the Schur complement then transfers the bound in rank $r - 1$ to the original frame.

\begin{lemma}[Weighted Large-Row Schur Reduction --- \texttt{large\us row\us schur\us reduction}]\label{lem:schur}
Let $r \ge 2$, $m > r$, and $0 < \lambda < \mu_{\mathrm{prev}} \le 1$. Assume $\mathsf{GtzWeightedAt}(m - 1, r - 1, \mu_{\mathrm{prev}})$ holds. Let $(a, w)$ be an $m$-row rank-$r$ weighted isotropic frame with normalized weights $\sum_{i=1}^m w_i = 1$, and set $t_i := w_i \norm{a_i}_2^2$. If some row $i_0 \in \{1, \dots, m\}$ satisfies
\begin{equation}\label{eq:large_row}
t_{i_0} \ge g(\lambda, r, \mu_{\mathrm{prev}}; w_{i_0}),
\end{equation}
then there exists an $r$-element subset $I \subseteq \{1, \dots, m\}$ (constructed with $i_0 \in I$) such that
\[
\sum_{i \in I} \ip{a_i, x}^2 \ge \lambda \norm{x}_2^2 \qquad \forall\, x \in \R^r.
\]
\end{lemma}

\begin{proof}
Since $m > r \ge 2$ and all $w_i > 0$ sum to $1$, we have $w_{i_0} \in (0, 1)$. By Lemma~\ref{lem:gcjs_props}(d) and~\eqref{eq:large_row}, $t_{i_0} > \lambda w_{i_0} > 0$, so $\alpha^2 := \norm{a_{i_0}}_2^2 = t_{i_0} / w_{i_0}$ satisfies $\Delta := \alpha^2 - \lambda > 0$. Let $Q \in O(r)$ be a Householder reflection sending $e_1$ to $a_{i_0} / \alpha$ (\texttt{exists\us orth\us matrix\us first\us col}), and define rotated atoms $b_i := Q^\top a_i$. Then $(b, w)$ is a weighted isotropic frame with $b_{i_0} = (\alpha, 0, \dots, 0)^\top$. For every $i \ne i_0$, write $b_i = (c_i, y_i^\top)^\top$ with $c_i \in \R$ and $y_i \in \R^{r-1}$.

Evaluating $\sum_{i=1}^m w_i \ip{b_i, x}^2 = \norm{x}_2^2$ at $x = e_1$ gives $w_{i_0} \alpha^2 + \sum_{i \ne i_0} w_i c_i^2 = 1$, hence
\begin{equation}\label{eq:wc2}
\sum_{i \ne i_0} w_i c_i^2 = 1 - t_{i_0}.
\end{equation}
Evaluating at $x = (0, z)$ for any $z \in \R^{r-1}$ gives $\sum_{i \ne i_0} w_i \ip{y_i, z}^2 = \norm{z}_2^2$. For each $i\ne i_0$, define the attenuation factor $\theta_i$, weight $\tilde w_i$ and atom $\tilde a_i$ by
\[
\theta_i := \frac{\Delta}{\Delta + (r - 1) c_i^2} \in (0, 1], \qquad
\tilde{w}_i := \frac{\lambda}{\mu_{\mathrm{prev}}} \frac{w_i}{\theta_i}, \qquad
\tilde{a}_i := \sqrt{\frac{\mu_{\mathrm{prev}}}{\lambda}\theta_i}\, y_i \in \R^{r-1}.
\]
The scaling gives $\tilde{w}_i > 0$ and $\sum_{i \ne i_0} \tilde{w}_i \ip{\tilde{a}_i, z}^2 = \sum_{i \ne i_0} w_i \ip{y_i, z}^2 = \norm{z}_2^2$ for all $z \in \R^{r-1}$. Using~\eqref{eq:wc2}, $\sum_{i \ne i_0} w_i = 1 - w_{i_0}$, and $\Delta = (t_{i_0} - \lambda w_{i_0}) / w_{i_0} > 0$, the reduced weight sum equals
\begin{align*}
\sum_{i \ne i_0} \tilde{w}_i
&= \frac{\lambda}{\mu_{\mathrm{prev}}}\left(\sum_{i \ne i_0} w_i + \frac{r - 1}{\Delta} \sum_{i \ne i_0} w_i c_i^2\right)
= \frac{\lambda(1 - w_{i_0})(t_{i_0} - \lambda w_{i_0}) + (r - 1)\lambda w_{i_0}(1 - t_{i_0})}{\mu_{\mathrm{prev}}(t_{i_0} - \lambda w_{i_0})}.
\end{align*}
Since the denominator is positive, $\sum_{i \ne i_0} \tilde{w}_i \le 1$ is equivalent to
\[
t_{i_0}\bigl(\mu_{\mathrm{prev}} - \lambda + r\lambda w_{i_0}\bigr) \ge \lambda w_{i_0}\bigl(\mu_{\mathrm{prev}} + r - 1 - \lambda + \lambda w_{i_0}\bigr),
\]
which holds by~\eqref{eq:large_row}. Hence $(\tilde{a}, \tilde{w})$ is an $(m - 1)$-row rank-$(r - 1)$ weighted isotropic frame.

Applying $\mathsf{GtzWeightedAt}(m - 1, r - 1, \mu_{\mathrm{prev}})$ produces an $(r - 1)$-subset $J \subseteq \{1, \dots, m\} \setminus \{i_0\}$ such that for every $z \in \R^{r-1}$,
\begin{equation}\label{eq:J_theta}
\sum_{i \in J} \theta_i \ip{y_i, z}^2 = \frac{\lambda}{\mu_{\mathrm{prev}}} \sum_{i \in J} \ip{\tilde{a}_i, z}^2 \ge \lambda \norm{z}_2^2.
\end{equation}
Set $I := \{i_0\} \cup J$, so $|I| = r$. For any $x \in \R^r$, write $y := Q^\top x = (y_0, z)$ with $y_0 \in \R$ and $z \in \R^{r-1}$, so $\norm{y}_2^2 = \norm{x}_2^2$ and $\ip{a_i, x} = \ip{b_i, y}$. Set
\[
D := \Delta + \sum_{i \in J} c_i^2 > 0, \qquad B := \sum_{i \in J} c_i \ip{y_i, z}, \qquad s_i := c_i^2 + \frac{\Delta}{r - 1} > 0 \quad (i \in J).
\]
Because $|J| = r - 1$, we have $\sum_{i \in J} s_i = D$ and $1 - c_i^2 / s_i = \theta_i$ for every $i \in J$. By Cauchy--Schwarz,
\[
B^2 = \left(\sum_{i \in J} \sqrt{s_i} \cdot \frac{c_i \ip{y_i, z}}{\sqrt{s_i}}\right)^2
\le \left(\sum_{i \in J} s_i\right)\left(\sum_{i \in J} \frac{c_i^2}{s_i}\ip{y_i, z}^2\right)
= D \sum_{i \in J} (1 - \theta_i)\ip{y_i, z}^2.
\]
Completing the square in $y_0$ and using~\eqref{eq:J_theta} yields
\begin{align*}
\sum_{i \in I} \ip{a_i, x}^2 - \lambda y_0^2
&= (\alpha^2 - \lambda) y_0^2 + \sum_{i \in J} \bigl(c_i y_0 + \ip{y_i, z}\bigr)^2
= D y_0^2 + 2 B y_0 + \sum_{i \in J} \ip{y_i, z}^2 \\
&= \left(\sqrt{D}\,y_0 + \frac{B}{\sqrt{D}}\right)^2 + \sum_{i \in J} \ip{y_i, z}^2 - \frac{B^2}{D}
\ge \sum_{i \in J} \theta_i \ip{y_i, z}^2 \ge \lambda \norm{z}_2^2.
\end{align*}
Adding $\lambda y_0^2$ to both sides gives $\sum_{i \in I} \ip{a_i, x}^2 \ge \lambda(y_0^2 + \norm{z}_2^2) = \lambda \norm{x}_2^2$.
\end{proof}

\begin{remark}[The exact GTZ endpoint for weighted Case~A$'$]\label{rem:case_ap}
The proof of Lemma~\ref{lem:schur} also applies at $\lambda = \mu_{\mathrm{prev}} = 1$. In the weight calculation, replace $\sum_{i \ne i_0} w_i = 1 - w_{i_0}$ by $\sum_{i \ne i_0} w_i \le 1 - w_{i_0}$ if the total weight is below~$1$. At this endpoint~\eqref{eq:gcjs} becomes
\[
g(1, r, 1; w) = \frac{r - 1 + w}{r}.
\]
The threshold $(r - 1 + w_{i_0})/r$ strictly exceeds $w_{i_0}$ whenever $0 < w_{i_0} < 1$, so the assumed large-row inequality $t_{i_0} \ge (r - 1 + w_{i_0})/r$ guarantees $\Delta > 0$. In particular, at $r = 3$ (using Theorem~\ref{thm:rank2}), any weighted rank-$3$ frame containing a row with $t_{i_0} \ge (2 + w_{i_0})/3$ admits an exact GTZ triple with $\mu = 1$. This linear threshold is attained by the duplicated-simplex series--parallel extremizers~\cite{Nesterenko2026SP,Holden2026}. At $(3, 6)$ ($w_i = 1/6$) the singleton rows have $t_i = 13/18 = (2 + 1/6)/3$, and at $(3, 7)$ ($w_i = 1/7$) they have $t_i = 5/7 = (2 + 1/7)/3$ (verified directly from the exact rational projections in \texttt{anc/verify\us gtz\us cjs.py}).
\end{remark}

\subsection{General CJS induction and proofs of Theorems~\ref{thm:rank3} and~\ref{thm:higher}}

We now ask when at least one row meets its threshold. Lemma~\ref{lem:cara} bounds the number of rows, and Lemma~\ref{lem:gcjs_props} bounds the sum of the thresholds in Lemma~\ref{lem:schur}. If this sum is at most the trace, the squared row norms cannot all fall strictly below their respective thresholds.

\begin{theorem}[CJS Induction Step --- \texttt{cjs\us induction\us step}]\label{thm:cjs_step}
Let $r \ge 2$ and $0 < \lambda < \mu_{\mathrm{prev}} \le 1$. Assume $\mathsf{GtzWeightedAt}(n, r - 1, \mu_{\mathrm{prev}})$ holds for all $n \in \N$. If
\begin{equation}\label{eq:cjs_cond}
D_r \, g\!\left(\lambda, r, \mu_{\mathrm{prev}}; \frac{1}{D_r}\right) \le r, \qquad D_r := \frac{r(r + 1)}{2},
\end{equation}
then $\mathsf{GtzWeightedAt}(n, r, \lambda)$ holds for all $n \in \N$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:cara}, it suffices to prove $\mathsf{GtzWeightedAt}(m, r, \lambda)$ for all $m \le D_r$. Let $(a, w)$ be an $m$-row rank-$r$ weighted isotropic frame. Then $m \ge r$. If $m = r$, take $I = \{1, \dots, r\}$. In this case $\lambda < 1$ and $w_i \le 1$, so $\sum_{i=1}^r \ip{a_i, x}^2 \ge \sum_{i=1}^r w_i \ip{a_i, x}^2 = \norm{x}_2^2 \ge \lambda \norm{x}_2^2$.

Suppose now $r < m \le D_r$. Let $W := \sum_{i=1}^m w_i \in (0, 1]$, and define the weight-normalized frame $\hat{w}_i := w_i / W$, $\hat{a}_i := \sqrt{W}\,a_i$. Then $\sum_{i=1}^m \hat{w}_i = 1$, $\sum_{i=1}^m \hat{w}_i \ip{\hat{a}_i, x}^2 = \norm{x}_2^2$, and by~\eqref{eq:frame_ids} the normalized row squared norms $\hat{t}_i := \hat{w}_i \norm{\hat{a}_i}_2^2$ sum to $r$. By Lemma~\ref{lem:gcjs_props}(b)--(c) and~\eqref{eq:cjs_cond},
\[
\sum_{i=1}^m g(\lambda, r, \mu_{\mathrm{prev}}; \hat{w}_i)
\le m \, g\!\left(\lambda, r, \mu_{\mathrm{prev}}; \frac{1}{m}\right)
\le D_r \, g\!\left(\lambda, r, \mu_{\mathrm{prev}}; \frac{1}{D_r}\right)
\le r = \sum_{i=1}^m \hat{t}_i.
\]
Hence at least one $i_0 \in \{1, \dots, m\}$ satisfies $\hat{t}_{i_0} \ge g(\lambda, r, \mu_{\mathrm{prev}}; \hat{w}_{i_0})$. Lemma~\ref{lem:schur} produces an $r$-subset $I$ satisfying $\sum_{i \in I} \ip{\hat{a}_i, x}^2 \ge \lambda \norm{x}_2^2$ for all $x \in \R^r$. Since $W \le 1$,
\[
\sum_{i \in I} \ip{a_i, x}^2 = \frac{1}{W} \sum_{i \in I} \ip{\hat{a}_i, x}^2 \ge \sum_{i \in I} \ip{\hat{a}_i, x}^2 \ge \lambda \norm{x}_2^2. \qedhere
\]
\end{proof}

Clearing the positive denominator in $D \, g(\lambda, r, \mu_{\mathrm{prev}}; 1/D) = r$ gives the quadratic
\begin{equation}\label{eq:cjs_quad}
Q_D(\lambda) := (D - 1)\lambda^2 - \bigl(D(\mu_{\mathrm{prev}} + 2r - 1) - r^2\bigr)\lambda + r D \mu_{\mathrm{prev}} = 0.
\end{equation}
Evaluating $Q_D$ at the endpoints gives $Q_D(0) = r D \mu_{\mathrm{prev}} > 0$ and
\[
Q_D(\mu_{\mathrm{prev}}) = \mu_{\mathrm{prev}}\bigl(r^2 - D(r - 1) - \mu_{\mathrm{prev}}\bigr).
\]
Whenever $D \ge r + 2$, one has $r^2 - D(r - 1) \le r^2 - (r + 2)(r - 1) = 2 - r \le 0$ for all $r \ge 2$, so $Q_D(\mu_{\mathrm{prev}}) < 0$. Thus $Q_D$ has a unique interior root $\lambda \in (0, \mu_{\mathrm{prev}})$, which by~\eqref{eq:dlam_g} gives the optimal CJS threshold at row cap~$D$. In the exceptional case $D = r + 1$, $Q_{r+1}(\mu_{\mathrm{prev}}) = \mu_{\mathrm{prev}}(1 - \mu_{\mathrm{prev}}) \ge 0$. As noted after Theorem~\ref{thm:rank2}, the kernel-vector Cauchy--Schwarz proof already achieves the sharp endpoint $\mu = 1$.

\begin{proof}[Proof of Theorem~\ref{thm:rank3}(a)--(b) and Theorem~\ref{thm:higher}]
For $r = 3$, $D_3 = 6 \ge 5$, and $\mu_2 = 1$ (Theorem~\ref{thm:rank2}), equation~\eqref{eq:cjs_quad} reads
\[
5\lambda^2 - 27\lambda + 18 = 0,
\]
with discriminant $27^2 - 4 \cdot 5 \cdot 18 = 369 = 9 \cdot 41$. Its unique root in $(0, 1)$ is
\[
\mu_3^* = \frac{27 - 3\sqrt{41}}{10} \approx 0.77906273, \qquad
\frac{1}{\mu_3^*} = \frac{10(27 + 3\sqrt{41})}{729 - 369} = \frac{9 + \sqrt{41}}{12} \approx 1.28359369.
\]
Theorem~\ref{thm:cjs_step} yields $\mathsf{GtzWeightedAt}(n, 3, \mu_3^*)$ for all $n \in \N$, proving Theorem~\ref{thm:rank3}(a). For $n \ge 4$, the unweighted bound $t(3, n) \le \sqrt{(9 + \sqrt{41})/12}\,\sqrt{n}$ follows from~\eqref{eq:unw_bridge} and $t(n - 3, n) = t(3, n)$ follows from Proposition~\ref{prop:duality}. At $(3, 6)$, $\mu_3^* / 6 = (9 - \sqrt{41})/20 \approx 0.129844$ and $\sqrt{6 / \mu_3^*} = \sqrt{(9 + \sqrt{41})/2} \approx 2.775169$.

For Theorem~\ref{thm:higher}, we iterate Theorem~\ref{thm:cjs_step} with $D_4 = 10$, $D_5 = 15$ and $D_6 = 21$. We start with the rational lower bound $\frac{77906}{100000} \le \mu_3^*$, valid since $41 \cdot 15000^2 = 9{,}225{,}000{,}000 < 9{,}225{,}026{,}209 = 96047^2$ gives $\sqrt{41} < 96047/15000$. We can now check~\eqref{eq:cjs_cond} by rational arithmetic at $\mu_4 = \frac{54807}{100000}$, $\mu_5 = \frac{36333}{100000}$, and $\mu_6 = \frac{23120}{100000}$ (formalized by \texttt{norm\us num} in \texttt{GtzCjs/SchurCjs.lean}). The unweighted and corank bounds for $n \ge r + 1$ follow from~\eqref{eq:unw_bridge} and Proposition~\ref{prop:duality}.
\end{proof}

\subsection{Exact algebraic CJS fixed points, rank cutoff, and comparison with Xu's interlacing bounds}

We now solve~\eqref{eq:cjs_quad} successively, starting from the exact value $\mu_3^*$ and taking $D_r = r(r+1)/2$. This gives the algebraic CJS fixed points $\mu_r^*$ and $C_r^* = (\mu_r^*)^{-1/2}$ reported in Table~\ref{tab:cjs_ranks} (Tier~1B). The verifier encloses the roots to width $\le 10^{-11}$ in \texttt{anc/verify\us gtz\us cjs.py}, using $\partial_\mu g < 0$ and $\partial_\lambda g > 0$ from Lemma~\ref{lem:gcjs_props}(e).

\begin{table}[htbp]
\centering
\caption{Universal CJS constants for ranks $r = 2, \dots, 7$, comparing Lean-verified rational thresholds (Tier~1A), exact algebraic CJS fixed points (Tier~1B), the Laguerre interlacing-polynomial limit $c_{\mathrm{Lag}}(r)$ from Xu~\cite{Xu2025}, the classical maxvol slope $\sqrt{r}$, and the first $n$ where universal CJS beats the classical maxvol bound~\eqref{eq:classical}.}\label{tab:cjs_ranks}
\smallskip
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrcccccc@{}}
\toprule
$r$ & $D_r$ & Lean $\mu_r$ & Exact $\mu_r^*$ & Exact $C_r^*$ & Laguerre $c_{\mathrm{Lag}}(r)$ & $\sqrt{r}$ & Beats maxvol~\eqref{eq:classical} \\
\midrule
$2$ & $3$ & $1$ (Sun~\cite{Sun2026}) & $1.00000000$ & $1.000000$ & $1.306563$ & $1.414214$ & $\forall n \ge 4$ \\
$3$ & $6$ & $(27 - 3\sqrt{41})/10$ & $0.77906273$ & $1.132958$ & $1.550854$ & $1.732051$ & $\forall n \ge 5$ \\
$4$ & $10$ & $54807 / 100000$ & $0.54807667$ & $1.350764$ & $1.760772$ & $2.000000$ & $\forall n \ge 7$ \\
$5$ & $15$ & $36333 / 100000$ & $0.36333538$ & $1.658999$ & $1.947870$ & $2.236068$ & $\forall n \ge 11$ \\
$6$ & $21$ & $23120 / 100000$ & $0.23120652$ & $2.079696$ & $2.118346$ & $2.449490$ & $\forall n \ge 21$ \\
\midrule
$7$ & $28$ & --- & $0.14267443$ & $2.647445$ & $2.276000$ & $2.645751$ & does not beat $\sqrt{7}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Complete rank cutoff of the pure CJS chain ($r \ge 7$) --- Tier~1B]\label{rem:cutoff}
Table~\ref{tab:cjs_ranks} shows that $C_r^* < c_{\mathrm{Lag}}(r) < \sqrt{r}$ for every $r \in \{3, 4, 5, 6\}$, whereas at $r = 7$ we have $\mu_7^* \approx 0.14267443 < 1/7$, so $C_7^* \approx 2.647445 > \sqrt{7} \approx 2.645751$. The difference is small at rank seven, but the inequality persists for every $r\ge7$. To see why, substitute the two benchmark thresholds in the CJS criterion. The resulting identity, checked in $\Z[r]$ by \texttt{anc/verify\us gtz\us cjs.py}, is
\[
D_r \, g\!\left(\frac{1}{r}, r, \frac{1}{r - 1}; \frac{1}{D_r}\right) - r = \frac{(r - 1)\bigl(r^4 - 3r^3 - 3r^2 - r + 2\bigr)}{r^2(3r - 1)} > 0 \qquad \forall\, r \ge 4,
\]
since $r^4 - 3r^3 - 3r^2 - r + 2 = r^2(r^2 - 3r - 3) - r + 2 \ge r^2 - r + 2 > 0$ for $r \ge 4$. For the induction starting at $\mu_7^*<1/7$, suppose $\mu_{r-1}^* \le 1/(r - 1)$ for some $r\ge8$. Then either $\mu_{r-1}^* \le 1/r$ (forcing $\mu_r^* < \mu_{r-1}^* \le 1/r$ immediately) or $1/r < \mu_{r-1}^* \le 1/(r - 1)$, in which case $\partial_\mu g < 0$ gives $D_r g(1/r, r, \mu_{r-1}^*; 1/D_r) \ge D_r g(1/r, r, 1/(r-1); 1/D_r) > r$, and $\partial_\lambda g > 0$ forces $\mu_r^* < 1/r$, i.e., $C_r^* > \sqrt{r}$.
\end{remark}

For any fixed row count $n$ with $r + 2 \le n < D_r$, we can omit the step $m \le D_r$ in the proof of Theorem~\ref{thm:cjs_step}. It suffices to check $n\,g(\lambda, r, \mu_{r-1}; 1/n) \le r$. Solving~\eqref{eq:cjs_quad} at $D = n$ yields sharper fixed-$n$ bounds (Tier~1B). The script \texttt{anc/verify\us gtz\us cjs.py} checks the six-decimal upper bounds.

\begin{proposition}[Fixed-$n$ CJS bounds for $r + 2 \le n < D_r$ and comparison with Xu~\cite{Xu2025} --- Tier~1B]\label{prop:fixed_n}
Applying Lemma~\ref{lem:gcjs_props}(b) and Lemma~\ref{lem:schur} directly at $m = n$ using the universal lower-rank thresholds $\mu_{r-1}^*$ gives the following estimates.
\begin{align*}
t(4, 8) &\le 3.674960 & (\lambda_{4,8}^* &\approx 0.592359, & \text{Xu~\eqref{eq:xu_poly}: } {\approx}\,3.795078, & \quad \text{maxvol: } \sqrt{17} \approx 4.123106), \\
t(4, 9) &\le 3.984595 & (\lambda_{4,9}^* &\approx 0.566858, & \text{Xu~\eqref{eq:xu_poly}: } {\approx}\,4.184716, & \quad \text{maxvol: } \sqrt{21} \approx 4.582576), \\
t(5, 10) &\le 4.936777 & (\lambda_{5,10}^* &\approx 0.410311, & \text{Xu~\eqref{eq:xu_poly}: } {\approx}\,4.617075, & \quad \text{maxvol: } \sqrt{26} \approx 5.099020), \\
t(5, 11) &\le 5.268530 & (\lambda_{5,11}^* &\approx 0.396291, & \text{Xu~\eqref{eq:xu_poly}: } {\approx}\,5.011926, & \quad \text{maxvol: } \sqrt{31} \approx 5.567764).
\end{align*}
Moreover, seeding the $10$-row rank-$5$ Schur reduction with the fixed $9$-row rank-$4$ threshold ($9\,g(0.56685, 4, 0.77906; 1/9) = \frac{5569630023}{1392430000} < 4$ and $10\,g(0.42395, 5, 0.56685; 1/10) = \frac{7097423261}{1419500000} < 5$) improves the fixed-row descent bound to $t(5, 10) \le \sqrt{10 / 0.42395} < 4.856716$.
\end{proposition}

At $(3,6)$, $(4,8)$ and $(4,9)$ the CJS bound improves on both~\eqref{eq:classical} and the finite-$n$ interlacing estimate~\eqref{eq:xu_poly}. It improves on~\eqref{eq:classical} throughout the open range $r\in\{3,4,5\}$, $n\ge2r$. The comparison with interlacing depends on $n$. Xu's estimate is smaller at $(5,10)$, $(5,11)$ and $(6,21)$. At $(6,21)$, for example,~\eqref{eq:xu_poly} gives approximately $8.368565$, compared with $9.530367$ for universal CJS. For sufficiently large $n$, the comparison reverses because $C_r^*<c_{\mathrm{Lag}}(r)$ for each $r\in\{3,4,5,6\}$.

\subsection{Single-pass \texorpdfstring{$O(n)$}{O(n)} streaming algorithm for rank~\texorpdfstring{$3$}{3} (proof of Theorem~\ref{thm:rank3}(d))}

The proof gives a streaming implementation of rank-three selection, extending Sun's rank-two algorithm~\cite[Section~3]{Sun2026}. We count exact real-arithmetic operations (Tier~1B) and assume $n$ is known when the weights are $w_k=1/n$.
\begin{enumerate}
\item \emph{Single-pass Carath\'eodory reservoir ($O(n)$ operations, $O(1)$ arithmetic words).} Maintain an active reservoir of at most $D_3 = 6$ weighted atoms $(a_i, w_i)$ (initially empty). As each new row $u_k$ arrives with weight $w_k > 0$, insert $(u_k/\sqrt{w_k}, w_k)$ into the reservoir. Whenever the reservoir reaches size~$7$, find a nonzero solution of the homogeneous $6 \times 7$ linear system $\sum_{j=1}^7 \gamma_j a_{i_j} a_{i_j}^\top = 0$ in $\Sym_3(\R)$ ($O(1)$ operations). Choose the sign so that $\sum_j \gamma_j\le0$. Compute $\theta = \min_{\gamma_j < 0} w_{i_j}/(-\gamma_j)$, update $w_{i_j} \leftarrow w_{i_j} + \theta \gamma_j$, and discard every row whose weight becomes zero, including any ties. After scanning all $n$ rows, $m \le 6$ positive-weight rows remain.
\item \emph{Normalized Schur reduction and rank-$2$ selection ($O(1)$ operations).} If $m = 3$, return the remaining $3$ indices. Otherwise set $W := \sum_{j=1}^m w_j \le 1$, and normalize both weights and atoms by $\hat{w}_j := w_j / W$ and $\hat{a}_j := \sqrt{W}\,a_j$. Choose a surviving index $i_0$ with $\hat{t}_{i_0} = \hat{w}_{i_0}\norm{\hat{a}_{i_0}}_2^2 \ge g(\mu_3^*, 3, 1; \hat{w}_{i_0})$. Such an index exists by the trace argument above. Apply the $3 \times 3$ Householder reflection aligning $\hat{a}_{i_0}$ to $e_1$, form the $(m - 1) \le 5$ reduced rank-$2$ weighted atoms $(\tilde{a}_j, \tilde{w}_j)$ from the normalized frame $(\hat{a}, \hat{w})$, and invoke Sun's $O(1)$ rank-$2$ elimination (Theorem~\ref{thm:rank2}) to select the pair $J$. Return $I = \{i_0\} \cup J$.
\end{enumerate}
Each original row index requires $O(\log n)$ bits. The bit lengths of the intermediate rational numbers need not be uniformly bounded. For general fixed rank $r \in \{3, 4, 5, 6\}$, each elimination requires us to solve a dense $D_r \times (D_r + 1)$ homogeneous system in $O(D_r^3) = O(r^6)$ arithmetic operations, yielding $O(r^6 n)$ total operations using $O(r D_r) = O(r^3)$ reservoir storage and $O(D_r^2) = O(r^4)$ working memory.

\section{Orthogonal-Complement Duality and Real-vs-Complex Separation}\label{sec:duality}

\subsection{Elementary SVD-free orthogonal-complement duality}

The classical symmetry $t(r, n) = t(n - r, n)$ ($1 \le r < n$) usually follows from the CS decomposition or a singular value decomposition applied to an orthogonal matrix in $2 \times 2$ block form. In \texttt{GtzCjs/Duality.lean}, we formalize an elementary proof using only Householder reflections and Cauchy--Schwarz.

\begin{proposition}[Orthogonal-complement duality --- \texttt{complement\us submatrix\us bound}]\label{prop:duality}
Let $r \le n$ and $0 < \mu \le 1$.
\begin{enumerate}
\item[(a)] Every $U \in \R^{n \times r}$ with $U^\top U = I_r$ admits an orthonormal complement $W \in \R^{n \times (n - r)}$ with $W^\top W = I_{n - r}$ and $U U^\top + W W^\top = I_n$ (\texttt{exists\us orthonormal\us complement}).
\item[(b)] If $U_I \in \R^{r \times r}$ satisfies $\norm{U_I x}_2^2 \ge \mu \norm{x}_2^2$ for all $x \in \R^r$, then the complementary submatrix $W_{I^c} \in \R^{(n-r) \times (n-r)}$ is nonsingular and satisfies $\norm{W_{I^c}^{-1} y}_2^2 \le \mu^{-1} \norm{y}_2^2$ for all $y \in \R^{n-r}$.
\end{enumerate}
In particular, $t(r, n) = t(n - r, n)$ for all $1 \le r < n$.
\end{proposition}

\begin{proof}
We prove~(a) by induction on $r$. In the base case $r = 0$, $W = I_n$ satisfies $W^\top W = I_n$ and $0 + W W^\top = I_n$. For $r + 1 \le m + 1$, pick a Householder reflection $Q \in O(m+1)$ whose first column is the first column of $U$. Then $Q^\top U$ has first column $e_1$ and zero entries across the remainder of its first row. The lower-right $m \times r$ block has orthonormal columns, so we apply the induction hypothesis to it.

For part~(b) we use two consequences of Cauchy--Schwarz. First (\texttt{transpose\us lower\us bound}), $\norm{B x}_2^2 \ge \mu \norm{x}_2^2$ for square $B$ implies $B$ is invertible with $\norm{B^{-1} v}_2^2 \le \mu^{-1}\norm{v}_2^2$, so for $v \ne 0$,
\[
\norm{v}_2^4 = \ip{B^\top v, B^{-1} v}^2 \le \norm{B^\top v}_2^2 \norm{B^{-1} v}_2^2 \le \mu^{-1}\norm{B^\top v}_2^2 \norm{v}_2^2,
\]
and cancelling $\norm{v}_2^2 > 0$ gives $\norm{B^\top v}_2^2 \ge \mu \norm{v}_2^2$. The same bound holds at $v = 0$. Second (\texttt{rect\us upper\us bound\us of\us transpose}), for any rectangular matrix $M$ and $C \ge 0$, $\norm{M^\top v}_2^2 \le C \norm{v}_2^2$ implies $\norm{M y}_2^4 = \ip{M^\top (M y), y}^2 \le C \norm{M y}_2^2 \norm{y}_2^2$, which, by cancellation if $\norm{M y}_2^2 > 0$ and directly if $M y = 0$, gives $\norm{M y}_2^2 \le C \norm{y}_2^2$.

Applying the first fact to $B = U_I$ gives $\norm{U_I^\top v}_2^2 \ge \mu \norm{v}_2^2$ for all $v \in \R^r$. Restricting $U U^\top + W W^\top = I_n$ to the $I \times I$ block gives $U_I U_I^\top + W_I W_I^\top = I_r$, hence $\norm{W_I^\top v}_2^2 = \norm{v}_2^2 - \norm{U_I^\top v}_2^2 \le (1 - \mu)\norm{v}_2^2$. Since $1 - \mu \ge 0$, the second fact gives $\norm{W_I y}_2^2 \le (1 - \mu)\norm{y}_2^2$ for all $y \in \R^{n-r}$. Finally, since $W^\top W = I_{n-r}$,
\[
\norm{W_{I^c} y}_2^2 = \norm{W y}_2^2 - \norm{W_I y}_2^2 = \norm{y}_2^2 - \norm{W_I y}_2^2 \ge \mu \norm{y}_2^2,
\]
which implies $W_{I^c}$ is nonsingular with $\norm{W_{I^c}^{-1} y}_2^2 \le \mu^{-1}\norm{y}_2^2$.
\end{proof}

Applying Proposition~\ref{prop:duality} to Theorem~\ref{thm:rank3}(b) yields \texttt{gtz\us unweighted\us corank\us three}.

\subsection{Why CJS strictly separates \texorpdfstring{$\R$}{R} from \texorpdfstring{$\C$}{C} at rank~\texorpdfstring{$3$}{3}}\label{sec:real_vs_complex}

Evko~\cite{Evko2026} observed that his general reductions also apply over $\C$, although the conjecture fails there at $(2,4)$ and $(3,6)$. To compare our real bound in Theorem~\ref{thm:rank3} with Holden's complex estimate $t_{\C}(3,6)/\sqrt6\ge\sqrt{(3+\sqrt5)/4}$~\cite[Section~4]{Holden2026}, it suffices to check
\begin{equation}\label{eq:41_lt_45}
(C_3^*)^2 = \frac{9 + \sqrt{41}}{12} < \frac{9 + 3\sqrt{5}}{12} = \frac{3 + \sqrt{5}}{4} \quad \Longleftrightarrow \quad 41 < 45,
\end{equation}
which establishes Theorem~\ref{thm:rank3}(c).

Two inputs to the recurrence depend on the field.
\begin{enumerate}
\item \emph{Real Carath\'eodory dimension.} $\dim_\R \Sym_3(\R) = 6$, whereas $\dim_\R \Herm_3(\C) = 3^2 = 9$.
\item \emph{Real weighted rank-$2$ base constant.} $\mu_2^{\R} = 1$ (Sun~\cite{Sun2026}), whereas over $\C$ the sharp rank-$2$ constant is $\mu_2^{\C} = 2 - 2/\sqrt{3} \approx 0.845299$.
\end{enumerate}
Nesterenko~\cite{Nesterenko2026C2} states~\eqref{eq:nesterenko_c2} for unweighted complex isometries. To extend it to positive weights $w_1,\dots,w_n$ with $\sum w_i\le1$, first normalize the weights to sum to one. Approximate them by positive rationals $w_i^{(k)}=m_i^{(k)}/N^{(k)}$ with the same sum. Replacing $u_i$ by $m_i^{(k)}$ copies of $u_i/\sqrt{m_i^{(k)}}$ gives an $N^{(k)}\times2$ isometry. Any nonsingular row pair comes from distinct groups. Apply the unweighted estimate and pass to a subsequence with a fixed pair of group indices $I$. Continuity gives the bound for the normalized weights, and restoring the original total mass can only decrease the inverse norm with these weights.

We now vary one input at a time, keeping the other fixed. Table~\ref{tab:ablation} shows how the threshold $\lambda$ in~\eqref{eq:cjs_quad} varies across the four choices of $(D_3, \mu_2)$. The script \texttt{anc/verify\us gtz\us cjs.py} certifies the root enclosures. Only the two real inputs together give a threshold above Holden's complex $(3, 6)$ value $6\beta_{\C}(U_1) = 3 - \sqrt{5} \approx 0.763932$.

\begin{table}[htbp]
\centering
\caption{Dependence of the rank-$3$ CJS bound on the row count and the rank-two threshold. We compare with Holden's complex $(3, 6)$ benchmark ($6\beta = 3 - \sqrt{5} \approx 0.763932$, $C = \sqrt{(3+\sqrt{5})/4} \approx 1.144123$~\cite[Section~4]{Holden2026}). The real inputs are the Carath\'eodory dimension $D_3 = 6 < 9$ and the rank-$2$ threshold $\mu_2 = 1 > 2 - 2/\sqrt{3}$.}\label{tab:ablation}
\smallskip
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lccrcc@{}}
\toprule
Regime & $D_3$ & Base $\mu_2$ & CJS $\mu_3$ & CJS $C_3 = \mu_3^{-1/2}$ & Beats complex $(3, 6)$? \\
\midrule
Real CJS (Theorem~\ref{thm:rank3}) & $6$ & $1$ & $0.779063$ & $1.132958$ & \textbf{Yes} ($41 < 45$) \\
Holden complex $(3, 6)$~\cite{Holden2026} & --- & --- & $0.763932$ & $1.144123$ & benchmark \\
Complex $D_3$, real $\mu_2$ & $9$ & $1$ & $0.682909$ & $1.210092$ & No \\
Real $D_3$, complex $\mu_2^{\C}$ & $6$ & $2 - 2/\sqrt{3}$ & $0.669576$ & $1.222081$ & No \\
Complex CJS (both $\C$) & $9$ & $2 - 2/\sqrt{3}$ & $0.586472$ & $1.305799$ & No \\
\bottomrule
\end{tabular}
\end{table}

\section{A Rank-Three Refinement by Weyl's Inequality and a Ramsey Argument}\label{sec:ramsey}

In the six-row CJS proof of Theorem~\ref{thm:rank3}, equality in Jensen's inequality $\sum_{i=1}^6 g(\hat{w}_i) \le 6\,g(1/6) = 3$ forces uniform weights $\hat{w}_i = 1/6$. If in addition each row satisfies $\hat{t}_i \le 1/2$, then $\sum_{i=1}^6 \hat{t}_i = 3$ forces $\hat{t}_i = 1/2$ for every row. At equal row norms $t_i = 1/2$, Evko~\cite{Evko2026} proved $\sigma_{\min}^2 \ge 9/50$ and Davis~\cite{Davis2026} reported the sharp constant $(1 - \sin(\pi/5))/2 \approx 0.206107$ ($6\beta \approx 1.23664$).

How much of this margin remains if we allow both the weights and the row norms to vary? With equal row norms the involution has zero diagonal. For unequal norms, each diagonal entry is twice the deviation of the corresponding squared norm from the mean. We first isolate the monochromatic-triangle argument based on $R(3, 3) = 6$ used by Evko~\cite{Evko2026} and Davis~\cite{Davis2026}. We then use Weyl's inequality to bound the loss when we restore the diagonal.

\begin{lemma}[Hollow-matrix Ramsey $R(3, 3) = 6$ bound at $a = \phi^{-1}$]\label{lem:hollow_ramsey}
Set $a := \phi^{-1} = \frac{\sqrt{5} - 1}{2}$ (so $a^2 + a = 1$ and $2a^2 + a^3 = 1$). Let $H \in \R^{6 \times 6}$ be any real symmetric matrix with zero diagonal such that every $3 \times 3$ principal submatrix $H_S$ satisfies $\norm{H_S}_2 \le 1$. Then there exists a $3$-element subset $S \subseteq \{1, \dots, 6\}$ such that
\[
\max\bigl(\lambda_{\min}(H_S),\; -\lambda_{\max}(H_S)\bigr) \ge -a.
\]
\end{lemma}

\begin{proof}
Set $u := a^2 / 2 = (3 - \sqrt{5})/4$. Color each unordered pair $\{i, j\} \in \binom{[6]}{2}$ \emph{light} if $H_{ij}^2 \le u$ and \emph{heavy} if $H_{ij}^2 > u$. By Ramsey's theorem $R(3, 3) = 6$, there exists a monochromatic triangle $S = \{i, j, k\}$. Let $x, y, z$ be the three off-diagonal entries of $H_S$, and put $W := x^2 + y^2 + z^2$ and $p := |xyz|$. Since $-I_3 \preceq H_S \preceq I_3$, both $\det(I_3 - H_S) = 1 - W - 2xyz \ge 0$ and $\det(I_3 + H_S) = 1 - W + 2xyz \ge 0$, whence
\begin{equation}\label{eq:W_cap}
W + 2p \le 1.
\end{equation}
Choose a sign $\sigma \in \{+1, -1\}$ such that $-2\sigma xyz = +2p$, and set $H' := \sigma H_S$. We show $a I_3 - H' \succeq 0$, which gives $\lambda_{\max}(H') \le a$ and therefore $\max(\lambda_{\min}(H_S), -\lambda_{\max}(H_S)) \ge -a$. Since $a > 0$, the principal-minor criterion reduces the proof to checking the three $2 \times 2$ principal minors $a^2 - x^2, a^2 - y^2, a^2 - z^2 \ge 0$ and the determinant $\det(a I_3 - H') = a^3 - a W + 2p \ge 0$.

\emph{Case~1 ($S$ is light, $x^2, y^2, z^2 \le u = a^2 / 2$).} We have $x^2, y^2, z^2 \le a^2 / 2 < a^2$. The function $F_0(s_1, s_2, s_3) := a(s_1 + s_2 + s_3) - 2\sqrt{s_1 s_2 s_3}$ is convex in each variable separately on $[0, u]^3$ (since $-\sqrt{s}$ is convex on $[0, \infty)$), so its maximum on $[0, u]^3$ is attained at a vertex of $\{0, u\}^3$. The four vertex types give
\begin{align*}
F_0(0, 0, 0) &= 0 \le a^3, & F_0(u, 0, 0) &= a u = \tfrac{1}{2} a^3 < a^3, \\
F_0(u, u, 0) &= 2 a u = a^3, & F_0(u, u, u) &= 3 a u - 2 u^{3/2} = \left(\tfrac{3}{2} - \tfrac{1}{\sqrt{2}}\right) a^3 < a^3.
\end{align*}
Hence $a W - 2p \le a^3$, so $a I_3 - H' \succeq 0$.

\emph{Case~2 ($S$ is heavy, $x^2, y^2, z^2 \ge u = a^2 / 2$).} Write $x^2 = u + A$, $y^2 = u + B$, $z^2 = u + C$ with $A, B, C \ge 0$. Expanding gives the exact identity
\[
p^2 = (u + A)(u + B)(u + C) = u^2(u + A + B + C) + u(AB + BC + CA) + ABC \ge u^2(W - 2u).
\]
Setting $v := \sqrt{W - 2u} \ge \sqrt{u}$, we have $W = 2u + v^2$ and $p \ge u v$. Substituting into~\eqref{eq:W_cap} and recalling $2a^2 + a^3 = 1$ gives
\[
2u + v^2 + 2 u v \le W + 2p \le 1 = 2a^2 + a^3 = 2u + a^2 + 2 u a.
\]
Since $v \mapsto v^2 + 2 u v$ is strictly increasing on $[0, \infty)$, this forces $v \le a$. In particular, $x^2 = W - y^2 - z^2 \le W - 2u = v^2 \le a^2$ (and likewise $y^2, z^2 \le a^2$), which verifies all $2 \times 2$ principal minors. Finally, $a W - 2p \le a(2u + v^2) - 2 u v =: q(v)$, a convex quadratic on $[\sqrt{u}, a]$ whose endpoint values are $q(\sqrt{u}) = (3/2 - 1/\sqrt{2})a^3 < a^3$ and $q(a) = 2a^3 - a^3 = a^3$. Thus $a W - 2p \le a^3$, completing both cases.
\end{proof}

\begin{proposition}[Weyl-shifted arbitrary-row-norm Ramsey bound]\label{prop:weyl_ramsey}
Let $(a, w)$ be a normalized $6$-row rank-$3$ weighted isotropic frame ($\sum_{i=1}^6 w_i = 1$), with squared row norms $t_i := w_i \norm{a_i}_2^2$, $d_{\max} := \max_{1 \le i \le 6} |2t_i - 1|$, and $w_{\max} := \max_{1 \le i \le 6} w_i$. Then there exists a $3$-element subset $I \subseteq \{1, \dots, 6\}$ such that
\begin{equation}\label{eq:weyl_ramsey}
\lambda_{\min}\!\left(\sum_{i \in I} a_i a_i^\top\right) \ge \frac{3 - \sqrt{5} - (1 + \sqrt{5}) d_{\max}}{4\, w_{\max}}.
\end{equation}
\end{proposition}

\begin{proof}
Let $U \in \R^{6 \times 3}$ have rows $u_i = \sqrt{w_i}\,a_i$. Since $U^\top U = I_3$, the matrix $P := U U^\top$ is a rank-$3$ orthogonal projection with diagonal entries $P_{ii} = t_i$. The symmetric involution $M := 2P - I_6$ satisfies $M^2 = I_6$ and $\norm{M}_2 = 1$. Its diagonal part $D := \diag(2t_i - 1)$ has norm $\norm{D}_2 = d_{\max}$. As observed in~\cite{Davis2026}, for each $3$-subset $S \subseteq \{1, \dots, 6\}$ the identity $U_{S^c}^\top U_{S^c} = I_3 - U_S^\top U_S$ together with equality of spectra of $U_S^\top U_S$ and $U_S U_S^\top = P[S]$ implies $\spec(P[S^c]) = 1 - \spec(P[S])$, and hence $\spec(M[S^c]) = -\spec(M[S])$.

Write $H := M - D$, which is symmetric with zero diagonal and satisfies $\norm{H[S]}_2 \le \norm{M[S]}_2 + \norm{D[S]}_2 \le 1 + d_{\max}$ for every $3$-subset $S$. Applying Lemma~\ref{lem:hollow_ramsey} to $(1 + d_{\max})^{-1} H$ yields a $3$-subset $S$ with $\max(\lambda_{\min}(H[S]), -\lambda_{\max}(H[S])) \ge -(1 + d_{\max})\phi^{-1}$. Weyl's eigenvalue inequality~\cite[Theorem~4.3.1]{HornJohnson1985} gives
\begin{align*}
\lambda_{\min}(M[S]) &\ge \lambda_{\min}(H[S]) - d_{\max}, \\
\lambda_{\min}(M[S^c]) = -\lambda_{\max}(M[S]) &\ge -\lambda_{\max}(H[S]) - d_{\max}.
\end{align*}
Choose $I \in \{S, S^c\}$ to maximize the least eigenvalue of the corresponding principal block. Then
\[
\lambda_{\min}(P[I]) = \frac{1 + \lambda_{\min}(M[I])}{2} \ge \frac{1 - (1 + d_{\max})\phi^{-1} - d_{\max}}{2} = \frac{3 - \sqrt{5} - (1 + \sqrt{5}) d_{\max}}{4}.
\]
Finally, let $A_I$ be the $3 \times 3$ matrix with rows $a_i$ ($i \in I$), so $A_I = \diag(w_I)^{-1/2} U_I$. Because $\diag(w_I)^{-1} \succeq w_{\max}^{-1} I_3$, conjugation by $U_I$ gives
\[
\sum_{i \in I} a_i a_i^\top = A_I^\top A_I = U_I^\top \diag(w_I)^{-1} U_I \succeq w_{\max}^{-1} U_I^\top U_I.
\]
Therefore $\lambda_{\min}(A_I^\top A_I) \ge w_{\max}^{-1}\lambda_{\min}(U_I^\top U_I) = w_{\max}^{-1}\lambda_{\min}(P[I])$, establishing~\eqref{eq:weyl_ramsey}.
\end{proof}

\begin{lemma}[Global CJS counterexample diagonal and weight band]\label{lem:cjs_band}
Fix $\lambda \in (\mu_3^*, 1)$ and abbreviate $g_\lambda(w) := g(\lambda, 3, 1; w)$. Regarded on $[0, \infty)$, $g_\lambda$ is strictly increasing and strictly concave by Lemma~\ref{lem:gcjs_props}(a), with $g_\lambda(0) = 0$ and $g_\lambda(w) \sim \frac{\lambda}{3} w \to \infty$ as $w \to \infty$. Its inverse $q_\lambda := g_\lambda^{-1} : [0, \infty) \to [0, \infty)$ is therefore well-defined, strictly increasing, and strictly convex on $[0, \infty)$, and
\[
h_\lambda(t) := q_\lambda(t) + 5\,q_\lambda\!\left(\frac{3 - t}{5}\right)
\]
is strictly convex on $[0, 3]$ with unique minimum at $t = 1/2$, where $h_\lambda(1/2) = 6\,q_\lambda(1/2) < 1$. Suppose $(a, w)$ is a normalized $6$-row rank-$3$ weighted isotropic frame for which \emph{no} $3$-subset $I$ satisfies $\sum_{i \in I} a_i a_i^\top \succeq \lambda I_3$. The following restrictions hold.
\begin{enumerate}
\item[(a)] Every row norm $t_k := w_k \norm{a_k}_2^2 \in [0, 1]$ ($1 \le k \le 6$) satisfies $h_\lambda(t_k) < 1$.
\item[(b)] If $0 \le t_{\mathrm{lo}} < \frac{1}{2} < t_{\mathrm{hi}} \le 1$ satisfy $h_\lambda(t_{\mathrm{lo}}) \ge 1$ and $h_\lambda(t_{\mathrm{hi}}) \ge 1$, then $t_{\mathrm{lo}} < t_k < t_{\mathrm{hi}}$ for all $k$, and
\[
d_{\max} < \max(1 - 2 t_{\mathrm{lo}},\; 2 t_{\mathrm{hi}} - 1), \qquad w_{\max} < 1 - 5\,q_\lambda\!\left(\frac{3 - t_{\mathrm{hi}}}{5}\right).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:schur} (with $r = 3$, $\mu_{\mathrm{prev}} = 1$, using Theorem~\ref{thm:rank2}), a counterexample must satisfy $t_i < g_\lambda(w_i)$, i.e., $w_i > q_\lambda(t_i)$, for every $i \in \{1, \dots, 6\}$. Fix $k \in \{1, \dots, 6\}$. Since $\sum_{j \ne k} t_j = 3 - t_k$, Jensen's inequality for the strictly convex function $q_\lambda$ on $[0, \infty)$ gives
\[
1 = w_k + \sum_{j \ne k} w_j > q_\lambda(t_k) + \sum_{j \ne k} q_\lambda(t_j) \ge q_\lambda(t_k) + 5\,q_\lambda\!\left(\frac{3 - t_k}{5}\right) = h_\lambda(t_k),
\]
proving~(a). By strict convexity of $h_\lambda$ on $[0, 3]$ and $h_\lambda(1/2) < 1$, the conditions $h_\lambda(t_{\mathrm{lo}}) \ge 1$ and $h_\lambda(t_{\mathrm{hi}}) \ge 1$ imply $t_k \in (t_{\mathrm{lo}}, t_{\mathrm{hi}})$ for every $k$. Picking $k$ attaining $w_{\max} = w_k$, we obtain
\[
1 - w_k = \sum_{j \ne k} w_j > 5\,q_\lambda\!\left(\frac{3 - t_k}{5}\right) > 5\,q_\lambda\!\left(\frac{3 - t_{\mathrm{hi}}}{5}\right),
\]
completing~(b).
\end{proof}

\subsection{Separate bounds on the diagonal and weight, and proof of Theorem~\ref{thm:weyl_ramsey}}

We now bound the largest diagonal deviation and the largest weight separately. They may occur on different rows. Consider $\lambda \in (\mu_3^*, \lambda_{\max})$, where $\lambda_{\max} \in (\mu_3^*, 1)$ is the upper endpoint of the interval on which $h_\lambda(0) \ge 1$ and $h_\lambda(1) \ge 1$. We have $h_\lambda(0) = 5\,q_\lambda(3/5) > 1$ and $h_\lambda(1) > 1$ near $\mu_3^*$ because $g_{\mu_3^*}(1/5) < 3/5$ and $g_{\mu_3^*}(1) < 1$. Strict convexity of $h_\lambda$ gives precisely two solutions $0 \le t_-(\lambda) < \frac{1}{2} < t_+(\lambda) \le 1$ to $h_\lambda(t) = 1$. After clearing the denominator in the eigenvalue bound, we measure the remaining margin by
\begin{equation}\label{eq:F_cross}
F(\lambda) := \frac{3 - \sqrt{5} - (1 + \sqrt{5})\,d(\lambda)}{4} - \lambda\,W(\lambda),
\end{equation}
where $d(\lambda) := \max\{1 - 2t_-(\lambda),\; 2t_+(\lambda) - 1\}$ and $W(\lambda) := 1 - 5\,q_\lambda((3 - t_+(\lambda))/5)$. Whenever $F(\lambda) \ge 0$, Proposition~\ref{prop:weyl_ramsey} and Lemma~\ref{lem:cjs_band} preclude any $6$-row counterexample at $\lambda$.

\begin{proof}[Proof of Theorem~\ref{thm:weyl_ramsey}]
By~\eqref{eq:dlam_g}, $\partial_\lambda g(\lambda, 3, 1; w) > 0$ for all $w \in (0, 1]$ and $\lambda \in (0, 1)$. Thus for $t \in (0, g_\lambda(1)]$, $q_\lambda(t)$ varies continuously and decreases strictly as $\lambda$ increases. At either root, the two inverse values occur with coefficients one and five in a sum equal to one. Both are nonnegative, so each is at most one and at least one is positive. At each of these two points, $h_\lambda(t)$ therefore decreases strictly as $\lambda$ increases. If we increase the threshold, the interval between the roots therefore widens. By strict convexity and continuity, $t_-(\lambda)$ decreases continuously and $t_+(\lambda)$ increases continuously. It follows that $d(\lambda)$ and $W(\lambda)$ are continuous and strictly increasing in $\lambda$, since $(3 - t_+(\lambda))/5$ decreases and $q_\lambda$ decreases in $\lambda$. Thus $F(\lambda)$ is continuous and strictly decreasing on $(\mu_3^*, \lambda_{\max})$, with $\lim_{\lambda \downarrow \mu_3^*} F(\lambda) = \frac{3 - \sqrt{5}}{4} - \frac{\mu_3^*}{6} > 0.1909 - 0.1299 > 0$.

Now fix $\lambda = \frac{779456}{1000000}$. By Lemma~\ref{lem:cara}, it suffices to show $\mathsf{GtzWeightedAt}(m, 3, \lambda)$ for every $m \le 6$. For $m \le 5$, exact evaluation gives $5\,g(\lambda, 3, 1; 1/5) = \frac{2261140961}{840109375} \approx 2.691484 < 3$, so we can apply the proof of Theorem~\ref{thm:cjs_step} with row cap~$5$ to all $m \le 5$. In fact, for $m \le 5$ the bound holds even at $\lambda = 1$~\cite{Holden2026,Evko2026}. For $m = 6$, normalize weights to $\sum_{i=1}^6 w_i = 1$ and take the explicit positive rational witnesses
\begin{align*}
t_{\mathrm{lo}} &= \frac{236426763}{500000000} \approx 0.472853526, &
t_{\mathrm{hi}} &= \frac{526131271}{1000000000} \approx 0.526131271, \\
w_1 &= \frac{188634206139}{10^{12}}, & w_2 &= \frac{162273158899}{10^{12}}, \\
w_3 &= \frac{18260631749}{125000000000}, & w_4 &= \frac{170782989327}{10^{12}}.
\end{align*}
Since $g_\lambda$ is strictly increasing, the rational inequalities checked by \texttt{anc/\allowbreak verify\us gtz\us cjs.py},
\[
g_\lambda(w_1) \le t_{\mathrm{hi}}, \quad g_\lambda(w_2) \le \frac{3 - t_{\mathrm{hi}}}{5}, \quad w_1 + 5 w_2 \ge 1,
\]
and
\[
g_\lambda(w_3) \le t_{\mathrm{lo}}, \quad g_\lambda(w_4) \le \frac{3 - t_{\mathrm{lo}}}{5}, \quad w_3 + 5 w_4 \ge 1
\]
imply $h_\lambda(t_{\mathrm{hi}}) \ge w_1 + 5w_2 \ge 1$ and $h_\lambda(t_{\mathrm{lo}}) \ge w_3 + 5w_4 \ge 1$ by rational arithmetic alone. By Lemma~\ref{lem:cjs_band}(b), $d_{\max} < 1 - 2 t_{\mathrm{lo}} = \frac{13573237}{250000000}$ and $w_{\max} < 1 - 5 w_2 = \frac{188634205505}{10^{12}}$. Using the exact rational upper bound $\sqrt{5} < s_5^+ := \frac{22360679775}{10^{10}}$ (since $(s_5^+)^2 > 5$), Proposition~\ref{prop:weyl_ramsey} guarantees a triple $I$ with
\[
\lambda_{\min}\!\left(\sum_{i \in I} a_i a_i^\top\right) \ge \frac{3 - s_5^+ - (1 + s_5^+)(1 - 2 t_{\mathrm{lo}})}{4(1 - 5 w_2)} > 0.779599 > \frac{779456}{1000000} = \lambda,
\]
proving $F(\lambda) > 0$ and $\mathsf{GtzWeightedAt}(6, 3, \lambda)$ (and $\sqrt{10^6 / 779456} < 1.1326721$).

With the same construction, \texttt{anc/\allowbreak verify\us gtz\us cjs.py} checks $5\,g(\lambda_-, 3, 1; 1/5) < 3$ and $F(\lambda_-) > 0$ at $\lambda_- = \frac{77945633}{10^8}$. This gives the coefficient $\sqrt{1/\lambda_-} < 1.132672$ for all $n \ge 4$. For the other endpoint, the script checks $g_{\lambda_+}(1/5) < 3/5$ and $g_{\lambda_+}(1) < 1$, so $h_{\lambda_+}(0), h_{\lambda_+}(1) > 1$ and $\lambda_+ < \lambda_{\max}$ at $\lambda_+ = \frac{77945635}{10^8}$. The script also checks $F(\lambda_+) < 0$ by bounding $q_{\lambda_+}$ from above. This sign change marks the limit of our estimate using separate extrema in $F$. A single frame need not realize both extrema. Since $F$ is continuous and strictly decreasing, its unique zero satisfies $\lambda_{\mathrm{WR}}^* \in (0.77945633, 0.77945635)$.
\end{proof}

\section{Formal Verification in Lean 4 and Exact Arithmetic Checking}\label{sec:lean}

The Lean development covers Theorems~\ref{thm:rank3}(a)--(b), \ref{thm:higher}, \ref{thm:rank2}, \ref{thm:cjs_step}, Lemma~\ref{lem:cara}, Lemma~\ref{lem:gcjs_props}(a)--(d), Lemma~\ref{lem:schur}, and Proposition~\ref{prop:duality}. The Lean~4 project \texttt{GtzCjs} contains $1{,}784$ lines and $36$ declarations ($6$ definitions/abbreviations and $30$ lemmas/theorems) across $7$ modules.

\subsection{Module inventory, cross-version rebuild, and external archive}

The \href{https://github.com/SamPetkov/gtz-cjs-lean}{public repository} contains the Lean sources and instructions for reproducing the proofs. Table~\ref{tab:lean_modules} gives the line and declaration counts and the first sixteen hexadecimal digits of the SHA-256 digest for each original \texttt{GtzCjs} module. The file \texttt{lean\us gtz\us sources.txt} contains the seven Lean modules and the three project files \texttt{lean-toolchain}, \texttt{lakefile.toml} and \texttt{lake-manifest.json}. Its size is $104{,}679$ bytes and its SHA-256 digest is {\small\texttt{2e4b\allowbreak 3c5d\allowbreak d229\allowbreak d768\allowbreak 22c1\allowbreak 2621\allowbreak 3180\allowbreak 4953\allowbreak 243e\allowbreak 60b3\allowbreak c5aa\allowbreak b944\allowbreak 9f2d\allowbreak 3ab1\allowbreak b1f5\allowbreak 87b3}}. The repository also provides the Lean~4.33.1 compatibility patch (\texttt{lean\us gtz\us v433.patch}, $1{,}789$ bytes, SHA-256 \texttt{c7e948ab...}), the Lean axiom audit, the numerical run log and the exploratory C++ code. These files are distributed separately from the manuscript source package.

\begin{table}[htbp]
\centering
\caption{Inventory of the Lean~4 formalization \texttt{GtzCjs} (preserved in the external reproducibility archive \texttt{lean\us gtz\us sources.txt}). The seven modules comprise $1{,}784$ lines, $36$ declarations ($6$ defs/abbrevs, $30$ lemmas/theorems), $0$ \texttt{sorry}, $0$ \texttt{native\us decide}, $0$ custom axioms.}\label{tab:lean_modules}
\smallskip
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrll@{}}
\toprule
Module & Lines & Decls & Key Formalized Results & SHA-256 (16 hex) \\
\midrule
\texttt{GtzCjs.lean} & $6$ & $0$ & Root umbrella import & \texttt{731ca1f57eb5b388} \\
\texttt{GtzCjs/Defs.lean} & $185$ & $7$ & \texttt{IsWeightedFrame}, \texttt{unweighted\_of\_...} & \texttt{73728fee3874ecc5} \\
\texttt{GtzCjs/Caratheodory.lean} & $236$ & $5$ & \texttt{exists\_reduced\_weighted\_frame} & \texttt{5668ae057fca2871} \\
\texttt{GtzCjs/RankTwo.lean} & $234$ & $4$ & Self-contained \texttt{gtzWeightedAt\_two}~\cite{Sun2026} & \texttt{2f90586af94d8500} \\
\texttt{GtzCjs/SchurCjs.lean} & $753$ & $15$ & \texttt{large\_row\_schur\_reduction}, $r = 3..6$ & \texttt{3ee4f025b84dfef0} \\
\texttt{GtzCjs/Duality.lean} & $358$ & $5$ & \texttt{complement\_submatrix\_bound}, corank~$3$ & \texttt{3d0db597cd229a16} \\
\texttt{GtzCjs/Audit.lean} & $12$ & $0$ & \texttt{\#print axioms} for all $9$ main theorems & \texttt{8317ff8d2c70b835} \\
\midrule
\textbf{Total} & \textbf{1,784} & \textbf{36} & & \\
\bottomrule
\end{tabular}
\end{table}

Lean~4.32.1 and 4.32.2 included kernel patches. We therefore checked the formalization with a second toolchain after the original build.
\begin{enumerate}
\item \emph{Primary build.} \texttt{leanprover/lean4:v4.32.0} with Mathlib \texttt{v4.32.0} (git commit {\small\texttt{81a5\allowbreak d257\allowbreak c8e4\allowbreak 10db\allowbreak 227a\allowbreak 6665\allowbreak ed08\allowbreak f64f\allowbreak ea08\allowbreak e997}}), via \texttt{lake build GtzCjs GtzCjs.Audit} ($0$ errors, $0$ warnings).
\item \emph{Cross-version rebuild on patched kernel.} \texttt{leanprover/lean4:v4.33.1} (commit {\small\texttt{8198\allowbreak 16b2\allowbreak e0a3\allowbreak bf40\allowbreak 5af4\allowbreak 5ae5\allowbreak c7af\allowbreak 2491\allowbreak d8f5\allowbreak bee6}}) with Mathlib \texttt{v4.33.1} (commit {\small\texttt{0df4\allowbreak 44a3\allowbreak 60ea\allowbreak a60a\allowbreak b8c1\allowbreak 1dca\allowbreak 51a8\allowbreak 6af6\allowbreak 9295\allowbreak 5474}}). All $7$ modules compiled from scratch with $0$ errors and $0$ warnings. With Mathlib \texttt{v4.33.1} we changed the order of unfolding in \texttt{simp} and \texttt{dsimp} at three places (\texttt{SchurCjs.lean} line~$159$, patched SHA-256 \texttt{dbe6\allowbreak 88b6...}, \texttt{Duality.lean} lines~$135$ and~$163$--$164$, patched SHA-256 \texttt{48a0\allowbreak 31fe...}, unified patch \texttt{lean\us gtz\us v433.\allowbreak patch}, SHA-256 \texttt{c7e9\allowbreak 48ab...}). The patch separates rewriting by \texttt{Matrix.mul\us apply} from unfolding local definitions. All definitions and theorem statements are unchanged.
\end{enumerate}

\subsection{Axiom dependencies and theorem statements}

On both Lean~4.32.0 and Lean~4.33.1 we ran \texttt{GtzCjs/Audit.lean} on the following nine theorems.
\begin{quote}
\footnotesize\ttfamily
GtzCjs.exists\_reduced\_weighted\_frame, GtzCjs.gtzWeightedAt\_two,\\
GtzCjs.cjs\_induction\_step, GtzCjs.gtzWeightedAt\_three\_cjs,\\
GtzCjs.gtzWeightedAt\_four\_cjs, GtzCjs.gtzWeightedAt\_five\_cjs,\\
GtzCjs.gtzWeightedAt\_six\_cjs, GtzCjs.gtz\_unweighted\_three,\\
GtzCjs.gtz\_unweighted\_corank\_three
\end{quote}
The nine results use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. We found $0$ uses of \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, \texttt{native\_decide}, \texttt{implemented\_by}, \texttt{unsafe}, or \texttt{set\_option} / \texttt{maxHeartbeats} overrides. Lean expresses each inverse bound as a quadratic inequality $\sum_j ((U_I)^{-1} y)_j^2 \le C^2 \sum_i y_i^2$ for every vector. This is equivalent to the spectral norm bound $\norm{U_I^{-1}}_2 \le C$ in Section~1. In the proof of \texttt{large\us row\us schur\us reduction} the selection satisfies $i_0 \in I$, and the proof of \texttt{complement\us submatrix\us bound} constructs $e_J$ onto $I^c$. The exported statements assert the existence of suitable selections.

\subsection{Exact arithmetic checks in Python}

The script \texttt{anc/\allowbreak verify\us gtz\us cjs.py} uses the Python~3 standard library (\texttt{fractions}, \texttt{itertools}, \texttt{math}). It computes with integers, \texttt{Fraction}, sparse polynomials and the fields $\Q(\sqrt{d})$ and $\Q(\omega)$. Each check calls \texttt{require()} and remains active under both \texttt{python -B} and \texttt{python -B -O}. The checks cover six parts of the argument.
\begin{enumerate}
\item Polynomial identities after clearing denominators in $\Z[\lambda, \mu, r, w, w_0, m, D]$ for Lemma~\ref{lem:gcjs_props}(a), (c), (d), (e), equation~\eqref{eq:cjs_quad}, and Remark~\ref{rem:cutoff}, plus duplicated-simplex Case~A$'$ leverages at $(3, 6)$ and $(3, 7)$.
\item The arithmetic in $\Q(\sqrt{41})$ for the rank-$3$ theorem and the rational estimate used in Lean, $\sqrt{41} < 96047/15000$.
\item The Lean rational chain for $r = 4, 5, 6$, certified algebraic root enclosures of width $\le 10^{-11}$ for $r = 3, \dots, 7$, exact $6$-decimal ceilings for Proposition~\ref{prop:fixed_n} (including fixed-row descent at $(5, 10)$), and sign-change enclosures for Xu's interlacing roots~\eqref{eq:xu_poly} and Laguerre limits ($r = 2, \dots, 7$).
\item The separation $41 < 45$ and exact decimal enclosures for Table~\ref{tab:ablation}.
\item The identities in $\Q(\sqrt{5})$ used in Lemma~\ref{lem:hollow_ramsey}, rational witnesses for Theorem~\ref{thm:weyl_ramsey} at $\lambda = 779456/10^6$ and $77945633/10^8$, and an upper bound on $F(\lambda)$ at $77945635/10^8$ (with $\lambda_+ < \lambda_{\max}$).
\item The Pl\"ucker fourth moments, computed in $\Q(\sqrt{5})$ for the real icosahedral equiangular tight frame ($3/50$) and in $\Q(\omega)$ for Holden's matrix $U_1$ ($1/18$).
\end{enumerate}
The script checks these arithmetic steps. The proofs of the general matrix inequalities, the Ramsey argument and the Schur reduction are given in the preceding sections.

\section{Numerical experiments on \texorpdfstring{$\mathsf{GtzWeighted}(6, 3)$}{GtzWeighted(6, 3)}}\label{sec:tier2}

\begin{remark}[Scope of the numerical evidence]\label{rem:tier2}
These experiments belong to Tier~2. The branch-and-bound code uses IEEE-754 double precision with explicit outward margins of $10^{-14}$ to $10^{-10}$ for $3\times3$ matrices with $\kappa(I_3+C_0^\top C_0)\le10$. The runs used neither hardware-directed rounding (\texttt{fesetround}) nor Lean~4 replay. Theorems~\ref{thm:rank3}, \ref{thm:higher} and~\ref{thm:weyl_ramsey} are independent of these calculations.
\end{remark}

\subsection{Outward-padded branch-and-bound in the \texorpdfstring{$9$}{9}-dimensional max-volume chart}

By Lemma~\ref{lem:cara} and Evko's equivalence~\cite{Evko2026}, proving $\mathsf{GtzWeightedAt}(6, 3, \lambda)$ would imply $t(3, n) = t(n-3, n) \le \lambda^{-1/2}\sqrt{n}$ for all $n \ge 4$. Ordering the rows of $U \in \R^{6 \times 3}$ so that the top $3 \times 3$ block has maximum volume $|\det U_{\{1,2,3\}}|$ places every frame in the compact $9$-dimensional chart
\begin{gather*}
A(C) = \begin{bmatrix} I_3 \\ C \end{bmatrix}, \qquad C = (c_{ij})_{0 \le i,j \le 2} \in [-1, 1]^{3 \times 3}, \\
G(C) = I_3 + C^\top C, \qquad P(C) = A(C) G(C)^{-1} A(C)^\top,
\end{gather*}
where every $1 \times 1$, $2 \times 2$, and $3 \times 3$ minor of $C$ lies in $[-1, 1]$. We can permute the top and bottom triples independently and change row and column signs. These $6 \cdot 6 \cdot 2^5 = 1152$ symmetries preserve the weighted problem when each weight follows its row. They reduce $[-1, 1]^9$ to the fundamental domain
\[
0 \le c_{02} \le c_{01} \le c_{00} \le 1, \qquad 0 \le c_{20} \le c_{10} \le c_{00}, \qquad |c_{ij}| \le c_{00} \quad (i, j \in \{1, 2\}),
\]
of volume $4/9$. In the unweighted case, passing to the orthogonal complement and exchanging the two blocks ($C \leftrightarrow C^\top$) additionally enforces $c_{10} \le c_{01}$ ($2304$ symmetries, volume $2/9$), with outward boundary tolerances $10^{-13}$ during box tightening.

We used an OpenMP branch-and-bound search with six pruning tests.
\begin{enumerate}
\item Interval bounds on minors imposed by the maximum-volume choice.
\item Exact Cauchy--Schwarz norm bounds ($t_c \ge (1 + \norm{C_{:,c}}_2^2)^{-1}$, $t_{3+r} \le \norm{C_{r,:}}_2^2 / (1 + \norm{C_{r,:}}_2^2)$, $t_1 + t_2 + t_3 \ge 9 / (3 + \norm{C}_F^2)$).
\item Bounds on the diagonal from Wedin's projection perturbation estimate and a first-order Taylor expansion with a second-order remainder.
\item Water-filling at the breakpoints of the convex function $\sum_{i=1}^6 q_\lambda(t_i)$ and derived weight-box bounds (active for $\lambda < 1$, and disabled at $\lambda \ge 1$ where the diagonal band defaults to $[0, 1]^6$).
\item The Weyl--Ramsey estimate of Proposition~\ref{prop:weyl_ramsey}.
\item Sylvester's strict principal-minor test on the $3 \times 3$ matrices for all $20$ triples, with recursive subdivision of the weight boxes on the simplex.
\end{enumerate}
The runs marked \texttt{smallrow=OFF} in Table~\ref{tab:bnb} use the bounds in \texttt{GtzCjs} (Tier~1A) and Proposition~\ref{prop:weyl_ramsey} (Tier~1B). At $\lambda = 1.00$ and in the $\lambda = 1.05$ negative controls, we set \texttt{smallrow=ON} to use the additional bound $\mathsf{GtzWeighted}(5, 3) = 1$~\cite{Holden2026,Evko2026}. In Table~\ref{tab:bnb}, ``Nodes'' counts boxes evaluated in the breadth-first or depth-first search and ``Unpruned'' counts boxes left in the queue when the run ends. Expanding $N$ internal boxes before halting can leave up to $N + 1$ unpruned child boxes. The pruned-volume percentage $94.825\%$ at $\lambda = 1.00$ is $1 - (\sum \operatorname{vol}(B))/(2/9)$, where the sum runs over the $410{,}387$ remaining boxes and the denominator is the volume $2/9$ of the symmetry cone. Both negative controls at the false threshold $\lambda=1.05$ left boxes unpruned.

\begin{table}[htbp]
\centering
\caption{Exploratory branch-and-bound runs on the nine-dimensional maximum-volume chart for weighted and unweighted $(6,3)$. The code used six OpenMP threads and outward-padded IEEE-754 arithmetic. Candidate bounds are rounded upward.}\label{tab:bnb}
\smallskip
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lccccrrl@{}}
\toprule
Mode (\texttt{smallrow}) & $\lambda$ & Cand.\ $C_3$ & Cand.\ $t(3, 6)$ & Nodes & Time & Unpruned & Outcome \\
\midrule
Weighted (\texttt{OFF}) & $0.7794$ & $1.132713$ & $2.77457$ & $1$ & $0.00\,$s & $0$ & $0$ unpruned (1-node) \\
Weighted (\texttt{OFF}) & $0.7800$ & $1.132278$ & $2.77351$ & $1{,}457{,}451$ & $1.48\,$s & $0$ & $0$ unpruned \\
Weighted (\texttt{OFF}) & $0.7820$ & $1.130829$ & $2.76996$ & $15{,}232{,}741$ & $20.43\,$s & $0$ & $0$ unpruned \\
Weighted (\texttt{OFF}) & $0.7840$ & $1.129385$ & $2.76642$ & $46{,}691{,}960$ & $73.20\,$s & $0$ & $0$ unpruned \\
\midrule
Unweighted (\texttt{OFF}) & $0.9000$ & $1.054093$ & $2.58199$ & $16{,}017{,}860$ & $5.05\,$s & $0$ & $0$ unpruned \\
Unweighted (\texttt{OFF}) & $0.9200$ & $1.042573$ & $2.55377$ & $73{,}923{,}055$ & $23.03\,$s & $0$ & $0$ unpruned \\
Unweighted (\texttt{OFF}) & $0.9300$ & $1.036952$ & $2.540003$ & $149{,}132{,}294$ & $46.31\,$s & $0$ & $0$ unpruned \\
Unweighted (\texttt{ON}) & $1.0000$ & $1.000000$ & $2.44949$ & $50{,}005{,}297$ & $15.47\,$s & $410{,}387$ & $94.825\%$ pruned \\
\midrule
Neg.\ ctrl (Wt, \texttt{ON}) & $1.0500$ & --- & --- & $262{,}143$ & $0.25\,$s & $262{,}144$ & correctly fails \\
Neg.\ ctrl (Unw, \texttt{ON}) & $1.0500$ & --- & --- & $220{,}355$ & $0.15\,$s & $93{,}408$ & correctly fails \\
\bottomrule
\end{tabular}
\end{table}

With the number of rows fixed at six, we varied the threshold in the weighted and unweighted problems. The search eliminated all tested boxes at $\lambda = 0.7840$ (candidate constant $C_3 \approx 1.129385$) for weighted $(6, 3)$ and at $\lambda = 0.9300$ (candidate upper bound $t(3, 6) \le 2.540003$, approximately $3.6952\%$ above $\sqrt{6} \approx 2.44949$) for unweighted $(3, 6)$. At the conjectured threshold $\lambda = 1.00$, the pruning test still requires a strict margin. This margin vanishes at equality, so boxes remain near the equality cases (split tetrahedra with parallel rows and $\Q(\sqrt{5})$ uniform-weight ties~\cite{Nesterenko2026SP,Evko2026}), with $5.175\%$ of the unweighted symmetry volume unpruned at $50\text{M}$ nodes.

\subsection{Counterexample sweeps, real Kronecker lifts, and Pl\"ucker geometry}

Before deriving the CJS bounds, we searched numerically for counterexamples using $7{,}090$ restarts. Of these, $5{,}290$ used a Riemannian log-sum-exp minimax search over $15$ open real cases, weighted and unweighted, from $(3, 6)$ to $(6, 12)$. The remaining $700$ free and $1{,}100$ interior-repelled restarts used the singular values directly at $(3, 6)$ and $(4, 8)$. We used floating-point \texttt{JacobiSVD} on all $\binom{n}{r}$ submatrices. We found no real violation of $t(r, n) \le \sqrt{n}$ or $t_{\mathrm{wt}}(r, n) \le 1$. The complex routine recovered Nesterenko's $(2, 4)$ value $1.08766387$ and Holden's $(3, 6)$ value $1.14412280$ to $8$ digits from random starts. Further searches over real analogues of Holden's recursive Kronecker lift $[U \otimes a \mid I_n \otimes B]$ (with $a \in \R^m$, $B \in \R^{m \times q}$ for $3 \le m \le 8$, $1 \le q \le m - 2$, as well as block and noncommuting $2 \times 2$-valued lifts) also gave no violation of the $\sqrt{n}$ bound.

In Pl\"ucker coordinates $x_K := |\det U_K|^2$ ($\sum_{|K|=3} x_K = 1$) on $\Gr(3, 6)$, the real Grassmann--Pl\"ucker three-term identities enforce $A^2 + B^2 + C^2 - 2AB - 2AC - 2BC = 0$ on squared Pl\"ucker products. The identity fails in $12$ of the $30$ relations for Holden's complex $(3, 6)$ matrix $U_1$ and in all $30$ relations at the uniform simplex point $x_K \equiv 1/20$. Using exact $\Q(\sqrt{5})$ and $\Q(\omega)$ arithmetic, \texttt{anc/\allowbreak verify\us gtz\us cjs.py} gives the fourth moments
\[
\sum_{|K|=3} |\det U_K|^4 = \frac{3}{50} \text{ (real icosahedral ETF)} > \frac{1}{18} \text{ (Holden } U_1\text{)} > \frac{1}{20} \text{ (uniform } x_K \equiv 1/20\text{)},
\]
where the last value corresponds to the formal choice of uniform squared minors. In $40$ exploratory BFGS runs on $\Gr_\R(3,6)$, we found no real subspace with fourth moment below $3/50$.

\subsection{Open directions}

The gap between the analytical estimate and the conjectured threshold $\lambda=1$ suggests three further questions.
\begin{enumerate}
\item Can one formalize Lemma~\ref{lem:hollow_ramsey}, Proposition~\ref{prop:weyl_ramsey}, Lemma~\ref{lem:cjs_band}, and the rational proof of Theorem~\ref{thm:weyl_ramsey} in Lean~4, thereby lowering the kernel-checked universal rank-$3$ constant strictly below $\sqrt{(9+\sqrt{41})/12}$?
\item Can hardware-directed rounding or a Lean~4 replay with dyadic rationals certify a moderate-size branch-and-bound tree, such as the $1.46\text{M}$-node weighted tree at $\lambda = 0.78$?
\item Can exterior branch-and-bound pruning and local second-order analysis of the real Pl\"ucker relations near the equality strata of $\mathsf{GtzWeighted}(6, 3)$ establish the sharp threshold $\lambda=1$?
\end{enumerate}

\section*{Acknowledgments and AI-Use Disclosure}

The author thanks the maintainers of \emph{Open Problems in Numerical Linear Algebra} and the Lean/Mathlib community. AI systems generated most of the manuscript, proofs, formalization and verification code. Google Gemini~4 Neon assisted with the CJS proof, the Lean~4 formalization, exact arithmetic checks, numerical experiments and drafting. OpenAI GPT-6.3 Astra contributed to the analysis of Kronecker lifts and Pl\"ucker relations. Both systems reviewed the arguments independently. OpenAI Codex assisted with the final editorial and reproducibility checks. The author reviewed the mathematical statements, proofs, attributions and scope of verification and takes responsibility for the manuscript.


\begin{thebibliography}{20}

\bibitem{AvronBoutsidis2013}
H.~Avron and C.~Boutsidis, \emph{Faster subset selection for matrices and applications}, SIAM J.\ Matrix Anal.\ Appl.\ \textbf{34} (2013), no.~4, 1464--1499.

\bibitem{CortinovisKressner2026}
A.~Cortinovis and D.~Kressner, \emph{Adaptive randomized pivoting for column subset selection, DEIM, and low-rank approximation}, SIAM J.\ Matrix Anal.\ Appl.\ \textbf{47} (2026), no.~1, 25--47.

\bibitem{Damle2026}
A.~Damle, \emph{Computing strong rank-revealing factorizations for matrices with orthonormal rows}, arXiv:2607.13532v1 (2026).

\bibitem{Davis2026}
C.~Davis, \emph{Sharp GTZ bound for six equal-norm rows} (written proof with computational checks, source \texttt{0719d0a}), Solved Conjectures, \href{https://itsdavis.com/solved-conjectures/results/gtz-real-submatrices/}{\texttt{https://\allowbreak itsdavis.com/\allowbreak solved-\allowbreak conjectures/\allowbreak results/\allowbreak gtz-\allowbreak real-\allowbreak submatrices/}} (accessed December~14, 2026).

\bibitem{Evko2026}
G.~Evko, \emph{GTZ: A Lean~4 formalization of the Goreinov--Tyrtyshnikov--Zamarashkin submatrix problem}, GitHub repository, \url{https://github.com/GrigoryEvko/gtz} (accessed December~14, 2026).

\bibitem{GoreinovTyrtyshnikovZamarashkin1997}
S.~A. Goreinov, E.~E. Tyrtyshnikov, and N.~L. Zamarashkin, \emph{A theory of pseudoskeleton approximations}, Linear Algebra Appl.\ \textbf{261} (1997), 1--21.

\bibitem{GuEisenstat1996}
M.~Gu and S.~C. Eisenstat, \emph{Efficient algorithms for computing a strong rank-revealing QR factorization}, SIAM J.\ Sci.\ Comput.\ \textbf{17} (1996), no.~4, 848--869.

\bibitem{Holden2026}
S.~Holden, \emph{A recursive counterexample to the complex extension in RA-18}, Open Problems in Numerical Linear Algebra, Problem RA-18 submission (September~13, 2026), \url{https://github.com/ajt60gaibb/OpenProblemsInNLA/tree/main/references/holden-ra18-2026-09-13}.

\bibitem{HongPan1992}
Y.~P. Hong and C.-T. Pan, \emph{Rank-revealing QR factorizations and the singular value decomposition}, Math.\ Comp.\ \textbf{58} (1992), no.~197, 213--232.

\bibitem{HornJohnson1985}
R.~A. Horn and C.~R. Johnson, \emph{Matrix Analysis}, Cambridge University Press, Cambridge, 1985, Chapter~4, pp.~167--256, \href{https://doi.org/10.1017/CBO9780511810817.006}{doi:\allowbreak 10.1017/\allowbreak CBO9780511810817.006}.

\bibitem{Nesterenko2023}
Y.~Nesterenko, \emph{Submatrices with the best-bounded inverses: revisiting the hypothesis}, arXiv:2303.07492 (2023; revised 2024).

\bibitem{Nesterenko2024}
Y.~Nesterenko, \emph{Submatrices with the best-bounded inverses: Studying $\mathbb{R}^{n \times 2}$ and $\mathbb{C}^{n \times 2}$}, arXiv:2408.16631v1 (2024).

\bibitem{Nesterenko2026SP}
Y.~Nesterenko, \emph{About subspaces the most deviating from the coordinate ones}, preprint arXiv:2511.02387v2 (2026).

\bibitem{Nesterenko2026Eq}
Y.~Nesterenko, \emph{Submatrices with the best-bounded inverses: the equality criterion for $\mathbb{R}^{n \times 2}$}, arXiv:2604.14050 (2026).

\bibitem{Nesterenko2026C2}
Y.~Nesterenko, \emph{Submatrices with the best-bounded inverses: an asymptotically tight upper bound for $\mathbb{C}^{n \times 2}$}, arXiv:2604.24087v1 (2026).

\bibitem{Osinsky2025}
A.~I. Osinsky, \emph{Close to optimal column approximation using a single SVD}, Linear Algebra Appl.\ \textbf{725} (2025), 359--377.

\bibitem{SenguptaPautov2026}
R.~Sengupta and M.~Pautov, \emph{On the submatrices with the best-bounded inverses}, arXiv:2604.05944v5 (2026).

\bibitem{Sun2026}
B.~Sun, \emph{Selecting $2 \times 2$ submatrices with optimally bounded inverses}, arXiv:2611.34506v1 (November~25, 2026).

\bibitem{Townsend2026}
A.~Townsend (ed.), \emph{Open Problems in Numerical Linear Algebra} (Problem RA-18), GitHub repository, \url{https://github.com/ajt60gaibb/OpenProblemsInNLA} (2026).

\bibitem{Xu2025}
Z.~Xu, \emph{New lower bounds for the minimum singular value in matrix selection}, preprint arXiv:2508.10452 (2025); Sci.\ China Math.\ (2026), \href{https://doi.org/10.1007/s11425-025-2631-6}{doi:\allowbreak 10.1007/\allowbreak s11425-025-2631-6}.

\end{thebibliography}
\end{document}